\documentclass[11pt]{article}
\usepackage{float}
\RequirePackage[T1]{fontenc}
\RequirePackage{lmodern}
\RequirePackage[margin=1.1in]{geometry}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\RequirePackage{booktabs,array}
\RequirePackage{microtype}
\RequirePackage{xcolor}
\RequirePackage{enumitem}
\RequirePackage{xurl}
\RequirePackage[hidelinks]{hyperref}
\RequirePackage{bookmark}
  \definecolor{publink}{rgb}{0.10,0.20,0.55}
  \definecolor{pubcite}{rgb}{0.00,0.40,0.20}
  \hypersetup{colorlinks=true,linkcolor=publink,urlcolor=publink,citecolor=pubcite,linktoc=page}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\adj}{adj}

\usepackage{placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns,fit}

\title{The Alon--Tarsi conjecture at orders $26$, $94$ and $118$}
\author{Nils Juenemann\\ {\small\href{mailto:arxiv@nilsjuenemann.de}{\texttt{arxiv@nilsjuenemann.de}}}}
\date{October 2026}
\hypersetup{pdftitle={The Alon-Tarsi conjecture at orders 26, 94 and 118},pdfauthor={Nils Juenemann}}

\begin{document}
\maketitle

\begin{abstract}
The Alon--Tarsi conjecture says that for every even $n$ the numbers of even and odd Latin squares of order $n$ differ.
It is known for $n = p \pm 1$ with $p$ an odd prime, and $n = 26$ has been the smallest open order. I prove it for
$n = 26$, $94$ and $118$, so that it holds for all even $n \le 118$. For $n = p + 3$ the conjecture follows whenever
$4K_6(p) \not\equiv 5 \pmod p$, where $K_6(p) = \sum_{j<p} j!\,6^{-j}$; below $10^6$ this fails only for $p = 59729$.
For $n = p + m$ I reduce the next $p$-adic digit to a signed count of Latin rectangles with $m$ rows and write this
count as a pairing in an algebra with commuting and anticommuting variables. For $m = 5$ a computer-assisted closed
form gives a Kurepa-type criterion, which settles $n = 94$ and $n = 118$ and, with Glynn's theorem for one
exceptional prime, all $n = p + 5$ with $7 \le p \le 300\,000$.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:1}

The \emph{sign} of a Latin square is the product of the signs of its $n$ rows and its $n$ columns, each read as a
permutation, and $L_n^e$ and $L_n^o$ denote the numbers of Latin squares of order $n$ with sign $+1$ and $-1$. Alon and
Tarsi \cite{AT} conjectured that $L_n^e \ne L_n^o$ for every even $n$. They needed this for a statement on list
colourings of graphs, and Huang and Rota \cite{HR} connected it with Rota's basis conjecture; the survey of Friedman
and McGuinness \cite{FM} describes many equivalent forms. The form I use is the coefficient
\[
  D_n = [x_{11}x_{12}\cdots x_{nn}] \det(X)^n
\]
of the product of all entries in the $n$-th power of the determinant of an $n \times n$ matrix $X$ of indeterminates.
Expanding the $n$ factors into permutations shows that $D_n$ is the number of Latin squares whose $n$ symbol
permutations have product of signs $+1$, minus the number of the others (Section~\ref{sec:2}). A Latin square is
\emph{row-even} if the product of the signs of its rows is $+1$, and $L_n^{re}$, $L_n^{ro}$ count the row-even and
row-odd squares. By conjugation $D_n = L_n^{re} - L_n^{ro}$, and by Janssen's identity
\cite[Theorem~3.2]{Janssen} (see also \cite[Proposition~2]{Wanless04} and \cite[(1.2)]{SW12}), the product of the row, column and symbol signs of a Latin square
is $(-1)^{\binom n2}$ (Janssen writes $(-1)^{\lfloor n/2 \rfloor}$, which is the same sign), so that
\[
  L_n^e - L_n^o = (-1)^{\binom n2} D_n .
\]
For odd $n \ge 3$, swapping two columns changes the sign of every row and shows $D_n = 0$; the conjecture is about even $n$.

\subsection{Historical context}

The conjecture is known for $n = p+1$ (Drisko \cite[Theorem~9]{Drisko97}) and for $n = p-1$ (Glynn \cite{Glynn}), where $p$ is an
odd prime. Glynn determines $D_{p-1}$ modulo $p$; Drisko determines $D_{p+1}$ modulo $p^3$, the first power of $p$ that
does not divide it. After his proof Drisko suggested trying the orders $p^k + 1$, $p + 3$ and $pq + 1$ next
\cite[Section~5]{Drisko97} (see also \cite[p.~6]{SW12}). Zappa \cite{Zappa} gave a doubling argument, from $n$ to $2n$, on
which Drisko \cite{Drisko98} based the case $n = 2^r p$, but Glynn \cite{Glynn} found a gap in it (see also
\cite[p.~7]{SW12}). The smallest even order not of the form $p \pm 1$ is $26$, and $n = 26$ has been the smallest open case
\cite[Corollary~3.4]{Glynn}, \cite[Section~1.1]{FM}. Stones and Wanless \cite{SW12} showed that Drisko's method cannot work for any of these: for every
$t \le n$ one has $D_{n+1} \equiv 0 \pmod{t^3}$ unless $t = n$ is an odd prime \cite[Corollary~3.7]{SW12}. For
$n = p+3$ the number $D_n$ is therefore divisible by $p^3$, and a proof along these lines needs the next $p$-adic
digit. Berndsen \cite[Section~2.9.4]{Berndsen} took the next step for the unipotent version at $n = p+2$ (see below) and
remarked that $p+3$, which would include $n = 26$, did not seem within reach of those techniques.

\subsection{Results}

The aim of this paper is to go one $p$-adic digit further. For $n = p+3$ the next digit can be computed in closed form.

\begin{theorem}\label{thm:1.1}
Let $p \ge 5$ be a prime and $n = p+3$, and let
\[
  K_6(p) = \sum_{j=0}^{p-1} j!\, 6^{-j} \pmod p .
\]
Then $D_n = n!\,(n-1)!\,U_n$ with an integer $U_n \equiv 0 \pmod p$, and
\[
  \frac{U_n}{p} \equiv -6\,\bigl(4K_6(p) - 5\bigr) \pmod p .
\]
In particular, if $4K_6(p) \not\equiv 5 \pmod p$, then $D_n$ is divisible by exactly $p^3$, and the Alon--Tarsi
conjecture holds for $n$.
\end{theorem}

Here $U_n$ is the signed number of normalised unipotent Latin squares defined below; the factor $n!(n-1)!$ is
divisible by exactly $p^2$, since $p \le n-1 < 2p$. For $p = 23$ one finds $K_6(23) \equiv 5$, so
$4K_6(23) - 5 \equiv 15$.

\begin{corollary}\label{cor:1.2}
The Alon--Tarsi conjecture holds for $n = 26$. More precisely, $D_{26} = L_{26}^{re} - L_{26}^{ro}$ satisfies
\[
  \frac{D_{26}}{23^3} \equiv 1 \pmod{23} .
\]
\end{corollary}

The condition of Theorem~\ref{thm:1.1} is a congruence for a sum of factorials, of the same kind as Kurepa's left
factorial hypothesis \cite{Kurepa}, which in its usual form (equivalent to Kurepa's original statement
$\gcd(!n, n!) = 2$ for $n > 1$, see \cite[Section~1]{Sami97}) asserts that $\sum_{j<p} j!$ is never divisible by an odd prime $p$; it is open and has been verified for all
odd primes $p < 2^{40}$ \cite{ABT}, and a proof claimed in \cite{BB04} was withdrawn \cite{BB11}. I checked all primes
$5 \le p < 10^6$ and found exactly one with $4K_6(p) \equiv 5$, namely $p = 59729$. Hence the conjecture holds for all
even $n = p+3$ with $p < 10^6$, $p \ne 59729$. Up to $300$ this adds the orders $26$, $34$, $50$, $56$, $64$, $76$, $86$, $92$, $116$, $134$, $142$, $154$, $160$, $170$, $176$, $184$, $202$, $214$, $236$, $244$, $254$, $260$, $266$, $274$, $286$, $296$
to the orders $p \pm 1$. Together with the theorems of Drisko and Glynn this gives the conjecture for all even
$n \le 92$.

The next open orders were $94 = 89 + 5$ and $118 = 113 + 5$. For $n = p + m$ with $m \ge 3$ the second $p$-adic digit
turns out to depend only on a signed count of Latin rectangles with $m$ rows (Section~\ref{sec:7}), which can be written
as a pairing of two powers in an algebra with commuting and anticommuting variables. For $m = 5$ I evaluate this pairing
in closed form: up to a rational factor, the generating function of these counts is the Euler series
$\sum_N (N+4)!\,x^N$ at $x = u/(1+6u)^3$ (Theorem~\ref{thm:closed}). The proof combines an elementary computation of
Pfaffian moments with an exact computer elimination of the anticommuting variables. As for $p + 3$, the second digit
becomes a Kurepa-type sum, now over the integer coefficients of a fixed power series that satisfies an explicit linear
differential equation (Theorem~\ref{thm:crit5}).

\begin{theorem}[computer-assisted]\label{thm:94}
The Alon--Tarsi conjecture holds for $n = 94$ and $n = 118$. More precisely,
\[
  \frac{D_{94}}{89^3} \equiv 1 \pmod{89}, \qquad \frac{D_{118}}{113^3} \equiv 96 \pmod{113} .
\]
\end{theorem}

Hence the conjecture holds for all even $n \le 118$, and by a result of Huang and Rota \cite{HR} also Rota's basis
conjecture in these dimensions over fields of characteristic zero. The smallest open order is now $120$
(Corollary~\ref{cor:comp}). The criterion of Theorem~\ref{thm:crit5} holds for all primes $7 \le p \le 300\,000$
except $p = 4787$, whose order $4792$ is covered by Glynn's theorem. Up to $300$ this adds, besides $94$ and $118$, the
orders $144$, $186$, $204$, $216$, $246$, $288$ and $298$.

The same method applies to Zappa's extension of the conjecture \cite{Zappa}. A Latin square of order $n$ is
\emph{unipotent} if all entries on its main diagonal are equal. Let $U_n$ be the number of unipotent Latin squares with
diagonal symbol $1$ and first row $(1, 2, \dots, n)$, each counted with the product of the signs of its $n$ symbol
permutations (the permutation of symbol $s$ maps each row to the column where $s$ occurs). Equivalently,
$(n-1)!\,U_n$ is the coefficient of the product of the off-diagonal entries in $\det(X)^{n-1}$
(Lemma~\ref{lem:2.4}). For even $n$ one has $D_n = n!\,(n-1)!\,U_n$, which was used in Theorem~\ref{thm:1.1}. By Janssen's
identity, $U_n = (-1)^{\binom n2}(U_n^e - U_n^o)$ in the notation of \cite[Section~1]{SW12}, where the parity of a
square is that of its rows and columns. The extended conjecture says that $U_n \ne 0$ for all $n$. For odd $n$ it is
known for $n = p$ (Drisko \cite{Drisko98}). Stones and Wanless proved $R_n^e \equiv R_n^o \pmod p$ for reduced
squares of order $n \ge p+2$ \cite[Theorem~3.5]{SW12} and remarked after that theorem, omitting the details, that
the numbers $R_n^\pi$ of reduced squares in the four parity classes $\pi$ allowed by Janssen's identity are all
congruent modulo $p$; together
with their Table~1, which expresses $U_n^e$ and $U_n^o$ through these numbers, this gives $p \mid U_{p+2}$. Berndsen
\cite[Theorem~2.25]{Berndsen} determined the next digit at $n = p+2$; up to the sign convention his result reads as
follows in the present normalisation, and Appendix~\ref{sec:A} gives a new proof.

\begin{theorem}[Berndsen]\label{thm:berndsen}
Let $p \ge 3$ be a prime. Then $U_{p+2} \equiv 0 \pmod p$ and
\[
  \frac{U_{p+2}}{p} \equiv \sum_{j=1}^{p-1} j!\,2^{-j} \pmod p .
\]
\end{theorem}

Berndsen checked that the sum is nonzero modulo $p$ for all primes $3 \le p < 2^{20}$ except $p = 234781$; my
computation up to $10^6$ agrees.

\subsection{The proof and its main ingredients}

The starting point is the \emph{circuit partition polynomial} $j_n(t)$ of the complete directed graph $K_n^*$ without
loops: the sum of $t^{c(T)}$ over all ways $T$ of decomposing the arcs into closed trails, where $c(T)$ is the number
of trails. It is divisible by $t(t+1)\cdots(t+n-2)$, and the quotient $g_n(t)$ satisfies
$U_n = (-1)^{n-1} g_n(1-n)$ for every $n$. Hence the conjecture asks that the integer polynomial $g_n$ does not vanish
at $t = 1-n$. The first new ingredient is a Lucas-type congruence modulo $p$ for these polynomials
(Theorem~\ref{thm:3.1}), proved by letting a cyclic group of order $p$ act on $p$ of the vertices. For $n = p + m$ it
shows that $g_n$ vanishes modulo $p$ to order at least $m-1$ at $t \equiv 1-m$. This is the obstruction of Stones and Wanless in
polynomial form, and it has a useful consequence: for $m \ge 3$ a Taylor expansion gives $g_n(1-n) \equiv g_n(1-m) \pmod{p^2}$. The
second $p$-adic digit of $U_n$ is therefore determined by the value of $g_n$ at the small integer $1-m$, a
\emph{ladder value}. At $t = -k$ the polynomial is a determinant power with only $k$ factors, and the ladder value
becomes a sum over $k$ partial derangements of the number of Eulerian circuits of the remaining graph. The BEST theorem
and the matrix-tree theorem turn the circuit counts into determinants, and after expanding the determinants, a sign
cancellation in sums over partial derangements (Lemma~\ref{lem:5.4}) collapses the sum to a short list of
configurations. For $k = 1$ and $k = 2$ this
gives closed formulas, and reducing them modulo $p^2$ gives the factorial sums above.

This explicit route stops at $k = 2$: the number of configurations grows quickly with $k$. For larger offsets the paper
takes a second route, which only works modulo $p^2$ but avoids the classification. A cyclic group argument shows that
modulo $p^2$ only $k$-tuples of derangements moving every vertex contribute, that is, Latin rectangles with $k+1$ rows
(Lemma~\ref{lem:7.1}). For even $k$ a M\"obius inversion over set partitions turns their signed count into a pairing
of two powers in an algebra whose number of variables depends only on $k$ (Theorem~\ref{thm:7.4}). This pairing
formula, and the congruence modulo $p$ of Lucas type that it implies (Theorem~\ref{thm:7.5}), are the main structural
results of the second part; the orders $94$ and $118$ are their first applications. Figure~\ref{fig:overview} shows how the parts of the proof fit together.

In combinatorial terms the pairing formula works as follows.
Section~\ref{sec:7} adds one more permutation $\pi_0$ to the rows $\pi_1, \dots, \pi_{k+1}$ of the rectangle. Lay the
permutation matrices of $\pi_0, \dots, \pi_{k+1}$ on top of each other. Row $v$ then has entries in the columns
$\pi_0(v), \dots, \pi_{k+1}(v)$, and the condition on the tuple says, row by row, which of these columns coincide. By inclusion and exclusion over set partitions, as in Gessel's
treatment of Latin rectangles \cite{GesselBAMS}, each row becomes a signed sum of patterns, and the $N$ rows give an
$N$-th power. The condition that every $\pi_i$ is a permutation concerns the columns and gives a second $N$-th power. What remains is to glue the patterns of the rows to those of the columns, and the pairing counts
these gluings. Draw the rows on one line and the columns on another, and join the glued pieces by lines. The sign of
the tuple is then, up to signs that depend only on single rows and columns, $(-1)$ to the number of crossings between
lines that join pieces of odd size, and configurations with two such lines of the same type cancel in pairs.
Anticommuting variables are a bookkeeping device for exactly this crossing parity, in the same way as the Pfaffian
records signed perfect matchings. The gain is that $N$ enters only as an exponent, while the number of variables stays
fixed. For five layers this makes generating functions, Gaussian integrals and the symmetry of antisymmetric
$6 \times 6$ matrices available.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\fontsize{8pt}{9.6pt}\selectfont,
  x=2.66cm, y=-1.6cm,
  box/.style={draw, rounded corners=2pt, align=center, text width=2.32cm, minimum height=1.12cm, inner sep=1.5pt,
    execute at begin node={\hyphenpenalty=10000\relax}},
  trunk/.style={box, fill=black!8, thick},
  bra/.style={box, fill=blue!8},
  brb/.style={box, fill=orange!14, dashed},
  res/.style={double, double distance=1pt, thick},
  arr/.style={-{Stealth[length=1.8mm]}, semithick},
  lab/.style={font=\fontsize{8pt}{9.6pt}\selectfont, inner sep=1.5pt}]
  \node[trunk] (A0) at (0,0) {$U_n = \pm g_n(1-n)$\\ Lemma~\ref{lem:2.4}};
  \node[trunk] (A1) at (1,0) {Lucas congruence\\ Theorem~\ref{thm:3.1}};
  \node[trunk] (A2) at (2,0) {ladder value\\ $g_n(1-m)$ modulo $p^2$\\ Proposition~\ref{prop:4.1}};
  \node[bra] (B2) at (2,1) {value $g_n(-2)$\\ Theorem~\ref{thm:5.5}};
  \node[bra] (B3) at (3,1) {second digit\\ Theorem~\ref{thm:6.1}};
  \node[bra] (B4) at (4,1) {$4K_6(p) \not\equiv 5$\\ Theorem~\ref{thm:1.1}};
  \node[bra, res] (B5) at (5,1) {order $26$\\ Corollary~\ref{cor:1.2}};
  \node[brb] (C0) at (0,2) {Latin rectangles\\ Lemma~\ref{lem:7.1}};
  \node[brb] (C1) at (1,2) {pairing formula\\ Theorem~\ref{thm:7.4}};
  \node[brb] (C2) at (2,2) {Pfaffian moments\\ Section~\ref{sec:7.4}};
  \node[brb] (C3) at (3,2) {closed form\\ Theorem~\ref{thm:closed}};
  \node[brb] (C4) at (4,2) {$S_5(p) \not\equiv 0$\\ Theorem~\ref{thm:crit5}};
  \node[brb, res] (C5) at (5,2) {orders $94$, $118$\\ Theorem~\ref{thm:orders94}};
  \draw[arr] (A0) -- (A1);
  \draw[arr] (A1) -- (A2);
  \draw[arr] (A2) -- node[lab, right] {$m = 3$} (B2);
  \draw[arr] (B2) -- (B3);
  \draw[arr] (B3) -- (B4);
  \draw[arr] (B4) -- (B5);
  \draw[arr] ($(A2.south)+(-0.6cm,0pt)$) |- ($(A2.south)!0.5!(B2.north) + (-0.6cm,0pt)$)
     -| node[lab, pos=0.75, right] {$m$ odd} (C0.north);
  \draw[arr] (C0) -- (C1);
  \draw[arr] (C1) -- (C2);
  \draw[arr] (C2) -- (C3);
  \draw[arr] (C3) -- (C4);
  \draw[arr] (C4) -- (C5);
  \draw[decorate, decoration={brace, mirror, amplitude=4pt}, thin]
    ($(C0.south west)+(0pt,-4pt)$) -- node[lab, below=4pt] {odd $m \ge 3$} ($(C0.south -| C1.east)+(0pt,-4pt)$);
  \draw[decorate, decoration={brace, mirror, amplitude=4pt}, thin]
    ($(C0.south -| C2.west)+(0pt,-4pt)$) -- node[lab, below=4pt] {$m = 5$} ($(C0.south -| C5.east)+(0pt,-4pt)$);
\end{tikzpicture}
\caption{The structure of the proof for $n = p + m$ with a prime $p$. The common part reduces $g_n(1-n) = \pm U_n$ modulo $p^2$ to the ladder value $g_n(1-m)$. The common part uses Lemma~\ref{lem:2.4}, Theorem~\ref{thm:3.1} with Corollary~\ref{cor:3.2}, and Proposition~\ref{prop:4.1}. The branch $m = 3$ evaluates this value in closed form (Lemmas~\ref{lem:5.1} to~\ref{lem:5.4} and Theorem~\ref{thm:5.5}), reduces it modulo $p^2$ (Theorem~\ref{thm:6.1}) and gives Theorem~\ref{thm:1.1} and the order $26$. The branch for odd $m$ writes it modulo $p^2$ as a signed count of Latin rectangles (Lemma~\ref{lem:7.1}, Corollary~\ref{cor:7.3}) and evaluates the count for $m = 5$ (Theorem~\ref{thm:7.4}, Section~\ref{sec:7.4}, Theorems~\ref{thm:closed} to~\ref{thm:orders94}).}
\label{fig:overview}
\end{figure}

\subsection{Organisation}

Sections~\ref{sec:2} to~\ref{sec:6} follow the first route and prove Theorem~\ref{thm:1.1}, and Section~\ref{sec:7}
follows the second route and proves Theorem~\ref{thm:94}. Section~\ref{sec:comp} reports the computations and
Section~\ref{sec:rem} the limits of the method. Appendix~\ref{sec:A} treats the order $p + 2$
(Theorem~\ref{thm:berndsen}), and Appendix~\ref{sec:B} describes the independent checks of the computations.
Readers interested only in the order $26$ need Sections~\ref{sec:2} to~\ref{sec:6} and the first paragraph of
Section~\ref{sec:comp}; anticommuting variables appear only in Section~\ref{sec:7}.

\section{The circuit partition polynomial}\label{sec:2}

Throughout, $V = [n]$ and arcs are ordered pairs $(u,v)$ of vertices. Let $K_n^*$ be the complete directed graph on $V$
with the $n(n-1)$ arcs $(u,v)$, $u \ne v$, and $K_n^\circ$ the complete directed graph with all $n^2$ arcs, loops
included. A directed graph is \emph{Eulerian} if every vertex has equal in-degree and out-degree. A \emph{transition
system} $T$ of a directed graph $G$ chooses at every vertex $v$ a bijection from the arcs entering $v$ to the arcs
leaving $v$; it exists only if $G$ is Eulerian. Following the chosen transitions decomposes the arcs of $G$ into closed trails; let $c(T)$ be their
number. The \emph{circuit partition polynomial} of $G$ is
\[
  j(G;t) = \sum_T t^{c(T)} .
\]
(so $j(G;t) = 0$ if $G$ is not Eulerian). It counts decompositions of the arc set into closed trails, weighted by $t$ per trail; it is a directed relative of the
Martin polynomial. I write $j_n(t) = j(K_n^*;t)$ and $J_n(t) = j(K_n^\circ;t)$. Since $K_n^*$ has $\prod_v (n-1)!$
transition systems,
\begin{equation}\label{eq:2.1}
  j_n(1) = ((n-1)!)^n .
\end{equation}
Figure~\ref{fig:transition} shows a transition system of $K_3^*$ and its closed trails.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  vx/.style={circle, draw=black!45, fill=black!4, minimum size=30pt, inner sep=0pt},
  ta/.style={thick, blue!70!black},
  tb/.style={thick, red!70!black, dashed},
  arr/.style={-{Stealth[length=2mm]}}]
  \node[vx] (1) at (0,0) {};
  \node[vx] (2) at (3.6,0) {};
  \node[vx] (3) at (1.8,2.8) {};
  \foreach \v/\pos/\anc in {1/below left/south west, 2/below right/south east, 3/above/north} {\node[\pos=1pt, inner sep=0pt] at (\v.\anc) {$\v$};}
  \foreach \u/\v in {1/2, 2/1, 2/3, 3/2, 1/3, 3/1}
    {\path (\u) to[bend left=26] coordinate[pos=0] (s-\u\v) coordinate[pos=1] (e-\u\v) (\v);}
  \draw[ta, arr] (1) to[bend left=26] (2);
  \draw[ta, arr] (2) to[bend left=26] (1);
  \draw[ta] (e-12) .. controls ($(e-12)!0.5!(s-21)!0.6!(2)$) .. (s-21);
  \draw[ta] (e-21) .. controls ($(e-21)!0.5!(s-12)!0.6!(1)$) .. (s-12);
  \draw[tb, arr] (1) to[bend left=26] (3);
  \draw[tb, arr] (3) to[bend left=26] (2);
  \draw[tb, arr] (2) to[bend left=26] (3);
  \draw[tb, arr] (3) to[bend left=26] (1);
  \draw[tb] (e-13) .. controls ($(e-13)!0.5!(s-32)!1.5!(3)$) .. (s-32);
  \draw[tb] (e-32) .. controls ($(e-32)!0.5!(s-23)!0.6!(2)$) .. (s-23);
  \draw[tb] (e-23) .. controls ($(e-23)!0.5!(s-31)!0.4!(3)$) .. (s-31);
  \draw[tb] (e-31) .. controls ($(e-31)!0.5!(s-13)!0.6!(1)$) .. (s-13);
  \begin{scope}[shift={(5.0,2.0)}, every node/.style={anchor=west}]
    \draw[ta] (0,0) -- (0.6,0); \node at (0.7,0) {$1 \to 2 \to 1$};
    \draw[tb] (0,-0.6) -- (0.6,-0.6); \node at (0.7,-0.6) {$1 \to 3 \to 2 \to 3 \to 1$};
    \node at (-0.05,-1.4) {$c(T) = 2$};
  \end{scope}
\end{tikzpicture}
\caption{A transition system $T$ of $K_3^*$. At each vertex the two entering arcs are paired with the two leaving arcs (curves inside the grey discs), and following these transitions gives the closed trails $1 \to 2 \to 1$ and $1 \to 3 \to 2 \to 3 \to 1$, so $c(T) = 2$. By \eqref{eq:2.1}, $K_3^*$ has $(2!)^3 = 8$ transition systems.}
\label{fig:transition}
\end{figure}

The loops of $K_n^\circ$ only contribute a linear factor each.

\begin{lemma}\label{lem:2.1}
Let $G$ be a directed graph, and let the vertex $v$ of in-degree $d$ carry a loop $\ell$. Then
$j(G;t) = (t+d-1)\, j(G - \ell; t)$. In particular $J_n(t) = (t+n-1)^n j_n(t)$.
\end{lemma}

\begin{proof}
Fix a transition system of $G$. Either it maps $\ell$ to itself, and then $\ell$ is a closed trail of its own and the
rest is a transition system of $G - \ell$; this gives $t\,j(G-\ell;t)$. Or it maps some arc $e \ne \ell$ entering $v$ to
$\ell$ and $\ell$ to some arc $f$ leaving $v$. Replacing the passage $e \to \ell \to f$ by the transition $e \to f$
gives a transition system of $G - \ell$ with the same number of closed trails. Conversely, each transition system of
$G - \ell$ arises in this way from exactly $d-1$ systems of $G$, one for each choice of the arc $e$ among the $d-1$ arcs
entering $v$ in $G - \ell$. (If $G$ is not Eulerian, neither is $G - \ell$, and both sides vanish.) The vertices
of $K_n^\circ$ have in-degree $n$, which gives the second statement.
\end{proof}

The polynomial has a determinant formula, which is a form of MacMahon's master theorem for the $\alpha$-permanent of
Vere-Jones \cite[(3)]{VereJones}. I give the short proof, since its ingredients are used later. Let $X = (x_{uv})$ be the
$n \times n$ matrix with $x_{uu} = 0$ and independent indeterminates $x_{uv}$ for $u \ne v$, one for each arc of
$K_n^*$. For a set $F$ of arcs write $x^F = \prod_{e \in F} x_e$, and let $E$ be the set of all arcs of $K_n^*$. It is
convenient to work in the ring $R = \Q[x_e : e \in E]/(x_e^2 : e \in E)$, in which a monomial survives only if it uses
each arc at most once. A \emph{partial derangement} is a permutation $\sigma$ of a subset $S_\sigma \subseteq V$
without fixed points; it is the set of arcs $(v, \sigma(v))$, $v \in S_\sigma$, and $c(\sigma)$ denotes its number of
cycles. Since $\sgn\sigma = (-1)^{|S_\sigma| - c(\sigma)}$, the expansion of $\det(I - X)$ into principal minors reads
\begin{equation}\label{eq:2.2}
  \det(I - X) = \sum_{\sigma} (-1)^{c(\sigma)} x^\sigma ,
\end{equation}
the sum over all partial derangements. Each monomial on the right uses at most one arc leaving each vertex.

\begin{lemma}\label{lem:2.2}
In $R$ one has $\log \det(I-X) = -\sum_H \mathrm{ec}(H)\, x^H$, where $H$ runs over the nonempty sets of arcs that form a
connected Eulerian graph and $\mathrm{ec}(H)$ is the number of Eulerian circuits of $H$, counted as cyclic sequences of
arcs. Consequently, for every integer $a \ge 0$ and every set $F \subseteq E$ of arcs,
\[
  [x^F] \det(I - X)^a = j(F;-a), \qquad\text{in particular}\quad [x^E] \det(I - X)^a = j_n(-a),
\]
where $j(F;t)$ is the circuit partition polynomial of the graph $(V, F)$.
\end{lemma}

\begin{proof}
As formal power series, $\log \det(I-X) = \operatorname{tr} \log(I-X) = -\sum_{k \ge 1} \operatorname{tr}(X^k)/k$. The
trace $\operatorname{tr}(X^k)$ is the sum of $x$ over the closed walks of length $k$ with a marked starting arc. In $R$
only walks with $k$ distinct arcs survive. Such a walk is an Eulerian circuit of its arc set $H$, with $|H| = k$ and a
marked start, and each Eulerian circuit has exactly $k$ starting arcs. This proves the first statement. Hence
$\det(I-X)^a = \exp(a \log \det(I-X)) = \exp\bigl(-a\sum_H \mathrm{ec}(H) x^H\bigr)$ in $R[a]$, a polynomial identity in
$a$ because the exponent is nilpotent. The coefficient of $x^F$ on the right is the sum, over all partitions of $F$
into blocks $H_1, \dots, H_k$ that are connected Eulerian graphs, of $(-a)^k \prod_i \mathrm{ec}(H_i)$. Choosing an
Eulerian circuit in each block is the same as choosing a transition system with $k$ closed trails, so the coefficient
is $\sum_T (-a)^{c(T)} = j(F;-a)$. For integers $a \ge 0$ the left side is an honest polynomial, and its image in $R$
has the same coefficient of $x^F$.
\end{proof}

The formula shows at once that $j_n$ has many integer roots, and it identifies the value at $t = 1-n$. For an
$n \times n$ $(0,1)$-matrix $M$ and $k \ge 1$ let $c_k(M) = [x^M] \det(X')^k$, where $X'$ is a matrix of $n^2$
independent indeterminates and $x^M$ is the product of the entries in the support of $M$. Expanding each of the $k$
factors by the Leibniz formula, $c_k(M)$ is the sum of $\prod_{i=1}^k \sgn\sigma_i$ over the ordered decompositions of $M$
into $k$ permutation matrices $P_{\sigma_1}, \dots, P_{\sigma_k}$. Let $J$ be the all-ones matrix.

\begin{lemma}\label{lem:2.3}
For $0 \le a \le n-2$ one has $j_n(-a) = 0$, and $j_n(1-n) = c_{n-1}(J - I)$. Consequently
\[
  j_n(t) = t(t+1)\cdots(t+n-2)\, g_n(t)
\]
with $g_n \in \Z[t]$ of degree $\binom{n-1}{2}$, and $c_{n-1}(J-I) = (-1)^{n-1}(n-1)!\, g_n(1-n)$.
\end{lemma}

\begin{proof}
By \eqref{eq:2.2}, every monomial of $\det(I-X)^a$ uses at most $a$ arcs leaving each vertex. Every vertex has $n-1$
arcs leaving it, so $[x^E]\det(I-X)^a = 0$ for $a \le n-2$, and Lemma~\ref{lem:2.2} gives the roots. For $a = n-1$ each
of the $n-1$ factors must contribute exactly one arc leaving every vertex, that is, a derangement $\sigma_i$ of all of
$V$, and the $n-1$ derangements must partition $E$. The coefficient of such a term is
$\prod_i (-1)^{c(\sigma_i)} = \prod_i (-1)^n \sgn \sigma_i = \prod_i \sgn\sigma_i$, since $n(n-1)$ is even. Summing over
all ordered decompositions of $J - I$ into $n-1$ permutation matrices gives $c_{n-1}(J - I)$. The polynomial $j_n$ has
integer coefficients and the distinct roots $0, -1, \dots, -(n-2)$, so the monic polynomial $t(t+1)\cdots(t+n-2)$ divides
it in $\Z[t]$ and $g_n \in \Z[t]$. Its degree is $\binom{n-1}{2}$,
since a transition system has at most $\binom n2$ closed trails (each has length at least $2$) and the decomposition
into $2$-cycles attains this. Finally, $(1-n)(2-n)\cdots(-1) = (-1)^{n-1}(n-1)!$.
\end{proof}

The next lemma connects these quantities with Latin squares. An ordered decomposition $(P_1, \dots, P_n)$ of $J$ into
permutation matrices is the same thing as a Latin square, with symbol $s$ in the cells of $P_s$; $P_s$ is the matrix of
the \emph{symbol permutation} of $s$, which maps each row to the column where $s$ occurs. Thus $D_n = c_n(J)$ is the
sum over all Latin squares of order $n$ of the product of the signs of their symbol permutations. Figure~\ref{fig:latinsquare} shows a Latin square of order $4$ and its symbol permutations.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \def\cw{0.42}
  \begin{scope}
    \foreach \r/\row in {1/{1,2,3,4}, 2/{2,4,1,3}, 3/{3,1,4,2}, 4/{4,3,2,1}} {
      \foreach \s [count=\col] in \row {
        \ifcase\numexpr\s-1\relax
          \fill[blue!18] ({(\col-1)*\cw},{-(\r-1)*\cw}) rectangle +(\cw,-\cw);
        \or
          \fill[orange!25] ({(\col-1)*\cw},{-(\r-1)*\cw}) rectangle +(\cw,-\cw);
        \or
          \fill[green!20] ({(\col-1)*\cw},{-(\r-1)*\cw}) rectangle +(\cw,-\cw);
        \or
          \fill[red!18] ({(\col-1)*\cw},{-(\r-1)*\cw}) rectangle +(\cw,-\cw);
        \fi
        \node at ({(\col-0.5)*\cw},{-(\r-0.5)*\cw}) {$\s$};
      }
    }
    \draw[step=\cw, thin] (0,0) grid (4*\cw,-4*\cw);
    \draw[thick] (0,0) rectangle (4*\cw,-4*\cw);
    \node[below] at (2*\cw,-4*\cw) {$L$};
    \node at (5.2*\cw,-2*\cw) {$\longleftrightarrow$};
  \end{scope}
  \foreach \s/\perm/\sg/\col in {1/{1,3,2,4}/{-1}/blue!18, 2/{2,1,4,3}/{+1}/orange!25,
                                 3/{3,4,1,2}/{+1}/green!20, 4/{4,2,3,1}/{-1}/red!18} {
    \begin{scope}[xshift={(6.4+(\s-1)*5.6)*\cw cm}]
      \foreach \j [count=\r] in \perm {
        \fill[\col] ({(\j-1)*\cw},{-(\r-1)*\cw}) rectangle +(\cw,-\cw);
        \node at ({(\j-0.5)*\cw},{-(\r-0.5)*\cw}) {$1$};
      }
      \draw[step=\cw, thin, black!45] (0,0) grid (4*\cw,-4*\cw);
      \draw[thick] (0,0) rectangle (4*\cw,-4*\cw);
      \node[below, align=center] at (2*\cw,-4*\cw) {$P_{\s}$\\ $\sgn = \sg$};
      \ifnum\s<4 \node at (4.8*\cw,-2*\cw) {$+$}; \fi
    \end{scope}
  }
\end{tikzpicture}
\caption{A Latin square $L$ of order $4$ and the matrices $P_s$ of its symbol permutations: $P_s$ has its entries $1$ in the cells of the symbol $s$, and $P_1 + P_2 + P_3 + P_4 = J$.}
\label{fig:latinsquare}
\end{figure}

\begin{lemma}\label{lem:2.4}
\begin{enumerate}
\item $D_n = L_n^{re} - L_n^{ro}$.
\item $c_{n-1}(J-I) = (n-1)!\,U_n$, with $U_n$ as in Section~\ref{sec:1}, and hence $U_n = (-1)^{n-1} g_n(1-n)$.
\item If $n$ is even, then $D_n = n!\, c_{n-1}(J - I) = n!\,(n-1)!\,U_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Exchanging the roles of rows and symbols, $(r,c,s) \mapsto (s,c,r)$, is a bijection on Latin squares. It turns the
symbol permutation of $s$ into the inverse of the permutation of row $s$ (as a map from columns to symbols), which has
the same sign.

(2) The decompositions of $J - I$ into $n-1$ permutation matrices $P_2, \dots, P_n$ are the unipotent Latin squares with
diagonal symbol $1$, where $P_1 = I$ has sign $+1$. Relabelling the symbols $2, \dots, n$ permutes the $P_s$ and does
not change the product of their signs. Each orbit has $(n-1)!$ elements and contains exactly one square with first row
$(1, 2, \dots, n)$. The second statement follows from Lemma~\ref{lem:2.3}.

(3) Let $(P_1, \dots, P_n)$ be a decomposition of $J$ and $P_1 = P_\pi$. Multiplying every $P_s$ on the right by
$P_\pi^{-1}$ gives a decomposition with first matrix $I$, and it changes the product of the signs by
$(\sgn \pi)^n = 1$. This is a bijection between the decompositions with $P_1 = P_\pi$ and those with $P_1 = I$, for each of
the $n!$ permutations $\pi$. The decompositions with $P_1 = I$ are counted by $c_{n-1}(J-I)$.
\end{proof}

Part (3) is Zappa's reduction to unipotent squares; for odd $n \ge 3$ the same map multiplies the sign by
$\sgn\pi$, and since $\sum_\pi \sgn\pi = 0$ this gives $D_n = 0$. In
the remaining sections I work with $g_n$. By Lemma~\ref{lem:2.4}, the Alon--Tarsi conjecture for even $n$ and Zappa's
extended conjecture for all $n$ both say that $g_n(1-n) \ne 0$.

\begin{remark}\label{ex:2.5}
For $n = 4$ one finds $j_4(t) = t(t+1)(t+2)\,(t^3 + 13t^2 + 74t + 128)$, so $g_4(-3) = -4$ and $U_4 = 4$,
$D_4 = 4!\,3!\cdot 4 = 576$. For $n = 5$ the polynomial $g_5(t) = t^6 + 34t^5 + 570t^4 + 6032t^3 + 38069t^2 + 125070t +
162000$ gives $U_5 = g_5(-4) = -24$.
\end{remark}

\section{A congruence modulo \texorpdfstring{$p$}{p}}\label{sec:3}

The following congruence describes $J_n$ modulo $p$ in terms of smaller orders. It is the polynomial behind the
divisibility results of Stones and Wanless \cite{SW10, SW12} and behind the cases of Drisko and Glynn. Put $J_0 = 1$.

\begin{theorem}\label{thm:3.1}
Let $p$ be a prime and $m \ge 0$. Then, coefficientwise modulo $p$,
\[
  J_{p+m}(t) \equiv J_p(t+m)\, J_m(t)\, (t^p - t)^m \pmod p .
\]
Moreover $J_p(t) \equiv \sum_{\tau} \prod_{C} f(V_C) \pmod p$, where $\tau$ runs over the permutations of $\Z_p$, $C$ over
the cycles of $\tau$, $V_C \in \Z_p$ is the sum of the elements of $C$, and $f(V) = t^p$ if $V = 0$ and $f(V) = t$
otherwise.
\end{theorem}

The idea is to let a cyclic group of order $p$ rotate $p$ of the vertices. Orbits of length $p$ vanish modulo $p$, and
the fixed transition systems have a simple structure: the remaining $m$ vertices behave like an independent copy of
$K_m^\circ$, and each of them contributes a factor $t^p - t$ after summing over a shift in $\Z_p$. Figure~\ref{fig:lucas} shows the contraction of the arcs through $M$ for $p = 5$ and $m = 2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  vx/.style={circle, draw, fill=white, inner sep=0pt, minimum size=13pt},
  mx/.style={rectangle, draw, fill=black!8, inner sep=0pt, minimum size=13pt},
  arr/.style={-{Stealth[length=1.8mm]}},
  cw/.style={arr, thick, blue!70!black},
  cd/.style={arr, semithick, red!70!black, densely dashed},
  ps/.style={arr, semithick, black!60, dash pattern=on 1.5pt off 1.5pt}]
  \def\R{1.15}
  \begin{scope}
    \foreach \a in {0,...,4} {\node[vx] (L\a) at ({90-72*\a}:\R) {$\a$};}
    \node[mx] (w1) at (2.75,0.35) {$w_1$};
    \node[mx] (w2) at (2.75,-0.85) {$w_2$};
    \node[draw, black!50, rounded corners=3pt, fit=(w1)(w2), inner sep=3pt,
          label={[font=\scriptsize]above:$M$}] {};
    \draw[arr, black!70] (120:1.75) arc[start angle=120, end angle=60, radius=1.75]
      node[midway, above, font=\scriptsize] {$\rho\colon x \mapsto x+1$};
    \draw[ps] (L0) to[bend left=12] (w1);
    \draw[ps] (w1) to[bend left=12] (L2);
    \draw[cw] (L0) to[bend right=8] node[pos=0.55, left, font=\scriptsize, inner sep=1pt] {class $w_1$} (L2);
    \draw[arr, black!60] (w1) to[bend left=25] (w2);
    \draw[arr, black!60] (w2) to[bend left=25] (w1);
    \node[font=\scriptsize, align=center] at (1.3,-1.75) {passage $0 \to w_1 \to 0 + \kappa_{w_1}$, $\kappa_{w_1} = 2$};
  \end{scope}
  \begin{scope}[xshift=6.6cm]
    \foreach \a in {0,...,4} {\node[vx] (R\a) at ({90-72*\a}:\R) {$\a$};}
    \foreach \a in {0,...,4} {
      \pgfmathtruncatemacro{\nb}{mod(\a+2,5)}
      \pgfmathtruncatemacro{\nc}{mod(\a+1,5)}
      \draw[cw] (R\a) -- (R\nb);
      \draw[cd] (R\a) to[bend left=28] (R\nc);
    }
    \begin{scope}[shift={(1.95,0.55)}, every node/.style={anchor=west, font=\scriptsize}]
      \draw[cw] (0,0) -- (0.5,0); \node at (0.55,0) {class $w_1$: $a \to a + 2$};
      \draw[cd] (0,-0.5) -- (0.5,-0.5); \node at (0.55,-0.5) {class $\delta = 1$: $a \to a + 1$};
    \end{scope}
    \node[font=\scriptsize, align=center] at (0.6,-1.75) {after contraction: classes $w_1$ and $1$ on $\Z_5$};
  \end{scope}
\end{tikzpicture}
\caption{The fixed transition systems in the proof of Theorem~\ref{thm:3.1} for $p = 5$ and $m = 2$. Left: the vertices of $\Z_5$, rotated by $\rho$, and $M = \{w_1, w_2\}$; a fixed system maps $(a, w_1)$ to $(w_1, a + \kappa_{w_1})$, and the passage $0 \to w_1 \to 2$ (dotted, $\kappa_{w_1} = 2$) is replaced by one arc of class $w_1$. Right: after the contraction every vertex of $\Z_5$ has one entering and one leaving arc of each class, shown here for the class $w_1$ and the class $\delta = 1$.}
\label{fig:lucas}
\end{figure}

\begin{proof}
Let $V = \Z_p \sqcup M$ with $|M| = m$, and let $A = V \times V$ be the arc set of $K_{p+m}^\circ$. A transition system is a
permutation $\Phi$ of $A$ such that each arc $e = (u,v)$ is mapped to an arc leaving $v$, and $c(\Phi)$ is its number
of cycles. Let $\rho$ act on $V$ by $x \mapsto x+1$ on $\Z_p$ and trivially on $M$. It acts on $A$, and by conjugation on
transition systems, preserving the number of cycles. Orbits have length $1$ or $p$, so $J_{p+m}(t)$ is congruent modulo
$p$ to the sum of $t^{c(\Phi)}$ over the systems with $\rho\Phi\rho^{-1} = \Phi$.

Let $\Phi$ be fixed by $\rho$. The arcs fixed by $\rho$ are those of $A_M = M \times M$. If $e \in A_M$, then $\Phi(e)$ is
fixed by $\rho$, so $\Phi$ maps $A_M$ to itself, and its restriction is an arbitrary transition system of
$K_m^\circ$ on $M$. The other arcs are permuted among themselves. For $w \in M$, the arcs $(a,w)$ with $a \in \Z_p$ are
mapped to arcs $(w,c)$ with $c \in \Z_p$, and $\Phi(a+1,w) = \rho\Phi(a,w)$ forces $\Phi(a,w) = (w, a+\kappa_w)$ for
some $\kappa_w \in \Z_p$. At the vertices of $\Z_p$, $\Phi$ is determined by its bijection at the vertex $0$, which is
arbitrary. Replace each passage $a \to w \to a + \kappa_w$ by a single arc of \emph{class} $w$ from $a$ to
$a + \kappa_w$, and give the arc $(a, a+\delta)$ with $\delta \in \Z_p$ the class $\delta$. This does not change the
number of cycles. Every vertex of $\Z_p$ now has one entering and one leaving arc of each class in
$\Gamma = \Z_p \sqcup M$, and the bijection at $0$ is a permutation $\pi$ of $\Gamma$. Thus the fixed systems correspond to the
triples (system on $K_m^\circ$, $\kappa \in \Z_p^M$, $\pi \in \operatorname{Sym}(\Gamma)$); conversely each triple defines a
fixed system, and different triples give different systems. The cycle count is the sum of the counts of the two
parts.

Give the class $x$ the displacement $\delta_x = x$ for $x \in \Z_p$ and $\delta_w = \kappa_w$ for $w \in M$. A cycle
$(x_1, \dots, x_l)$ of $\pi$ with total displacement $V = \sum_i \delta_{x_i}$ describes the walks that start at some
vertex $b$ with class $x_1$ and return to class $x_1$ at the vertex $b + V$. The $pl$ arcs with these classes therefore
form $p$ cycles if $V = 0$, and, since $p$ is prime and so $V$ generates $\Z_p$, one cycle of length $pl$ otherwise; the contribution is $f(V)$. Hence
\begin{equation}\label{eq:3.1}
  J_{p+m}(t) \equiv J_m(t) \sum_{\kappa \in \Z_p^M} \sum_{\pi} \prod_{C} f(V_C) \pmod p .
\end{equation}
For $m = 0$ this is the second statement of the theorem; call its right side $Z(t)$.

Now sum over $\kappa$. Consider a cycle of $\pi$ that contains $k \ge 1$ classes from $M$. Its displacement is a fixed
element of $\Z_p$ plus the sum of the $k$ shifts $\kappa_w$ of its classes, so it takes every value of $\Z_p$ exactly
$p^{k-1}$ times. The cycle contributes $p^{k-1}(t^p + (p-1)t)$, which is $\equiv t^p - t$ if $k = 1$ and $\equiv 0$ if
$k \ge 2$. Different cycles involve different shifts, so modulo $p$ only the permutations $\pi$ survive in which the
$m$ classes of $M$ lie in different cycles, and each of these $m$ cycles gives $t^p - t$. Such a $\pi$ is described by
the set $U \subseteq \Z_p$ of elements lying in the cycles through $M$, by the distribution of $U$ onto these $m$
cycles, and by a permutation $\tau$ of $\Z_p \setminus U$. Each cycle through $w \in M$ is $w$ followed by a list of
elements of $U$, and there are $m(m+1)\cdots(m+|U|-1)$ ways to distribute $U$ onto $m$ labelled lists. Hence the double
sum in \eqref{eq:3.1} is congruent to $(t^p - t)^m\, Y$ with
\[
  Y = \sum_{U \subseteq \Z_p} m(m+1)\cdots(m+|U|-1) \sum_{\tau \in \operatorname{Sym}(\Z_p \setminus U)}
      \prod_{C} f(V_C) .
\]

It remains to show $Y \equiv Z(t+m)$. Modulo $p$ one has $(t+m)^p \equiv t^p + m$, so the function $f$ for the variable
$t+m$ is $f + m$. Expanding,
\[
  Z(t+m) \equiv \sum_{\tau \in \operatorname{Sym}(\Z_p)} \prod_C \bigl(f(V_C) + m\bigr)
  = \sum_{\tau} \sum_{\mathcal A} m^{|\mathcal A|} \prod_{C \notin \mathcal A} f(V_C),
\]
where $\mathcal A$ runs over the sets of cycles of $\tau$. Group the terms by the union $U$ of the cycles in
$\mathcal A$. The cycles in $\mathcal A$ form a permutation of $U$, and
$\sum_{\sigma \in \operatorname{Sym}(U)} m^{c(\sigma)} = m(m+1)\cdots(m+|U|-1)$. This gives $Y$. Since
$J_p \equiv Z$ as polynomials, $J_p(t+m) \equiv Z(t+m) \equiv Y$, and the theorem follows.
\end{proof}

For $g_n$ the theorem reads as follows. Put $g_1 = g_2 = 1$; this agrees with Lemma~\ref{lem:2.3}, since $j_1 = 1$ and
$j_2 = t$.

\begin{corollary}\label{cor:3.2}
Let $p$ be a prime and $m \ge 1$. Then in $\F_p[t]$
\[
  (t + m - 1)\, g_{p+m}(t) = g_p(t+m)\, g_m(t)\, (t^p - t)^m .
\]
In particular, the polynomial $g_{p+m}$ is divisible by $(t + m - 1)^{m-1}$ modulo $p$.
\end{corollary}

\begin{proof}
By Lemmas~\ref{lem:2.1} and~\ref{lem:2.3}, $J_n = (t+n-1)^n (t)_{n-1} g_n$ with
$(t)_{k} = t(t+1)\cdots(t+k-1)$. Modulo $p$, with $n = p+m$, one has $t + n - 1 \equiv t + m - 1$ and
$(t)_{n-1} = (t)_{m-1}\,(t+m-1)\,(t+m)(t+m+1)\cdots(t+m+p-2)$. Inserting this into Theorem~\ref{thm:3.1} and
cancelling the common nonzero factors $(t+m-1)^{n}(t)_{m-1}(t+m)\cdots(t+m+p-2)$ in the domain $\F_p[t]$ gives the
identity. The factor $t^p - t = \prod_{c \in \F_p}(t-c)$ contains $t + m - 1$ once, so $(t^p - t)^m/(t+m-1)$ is divisible
by $(t+m-1)^{m-1}$.
\end{proof}

At $t \equiv 1 - n \equiv 1 - m$ the corollary gives $g_n(1-n) \equiv 0 \pmod p$ for $m \ge 2$, that is,
$p \mid U_n$. For reduced squares this divisibility is \cite[Theorem~3.5]{SW12}, and for unipotent squares it follows from the
remark after that theorem together with \cite[Table~1]{SW12} (Section~\ref{sec:1}); Corollary~\ref{cor:3.2} gives a
different proof. At
the other end, for $n = p$ one has $1 - p \equiv 1$, so $U_p = (-1)^{p-1} g_p(1-p) \equiv g_p(1) = ((p-1)!)^{p-1} \equiv 1 \pmod p$
by \eqref{eq:2.1} and Wilson's theorem; this is Drisko's theorem for unipotent squares of prime order \cite{Drisko98}.
The congruence of Corollary~\ref{cor:3.2} is a statement about polynomials, not only about values, and the next section
uses this to go one step further.

\section{The second digit sits at a ladder value}\label{sec:4}

Corollary~\ref{cor:3.2} says more than $p \mid g_n(1-n)$: modulo $p$, the whole polynomial $g_n$ vanishes to order
at least $m - 1$ at $t \equiv 1-m$. The points $1-n$ and $1-m$ differ by $p$, and a Taylor expansion between them turns the
order of vanishing into a congruence modulo $p^2$. I call the values $g_n(-k)$ at the integers $1 \le k \le n-2$ the
\emph{ladder values}; they lie at the forced roots of $j_n$. Figure~\ref{fig:ladder} shows their positions and the step from $1-m$ to $1-n$.

\begin{proposition}\label{prop:4.1}
Let $p$ be a prime and $n = p + m$ with $m \ge 3$. Then $g_n(1-m) \equiv 0 \pmod p$ and
$g_n(1-n) \equiv g_n(1-m) \pmod{p^2}$.
\end{proposition}

\begin{proof}
Write $g_n(1 - m - p) = \sum_{k \ge 0} c_k (-p)^k$ with the integers $c_k = g_n^{(k)}(1-m)/k!$. The terms with $k \ge 2$
are divisible by $p^2$. If $m \ge 3$, Corollary~\ref{cor:3.2} shows that $g_n$ vanishes modulo $p$ to order at least
$2$ at $1-m$, so $c_0 = g_n(1-m) \equiv 0$ and $c_1 \equiv 0 \pmod p$, and the term with $k = 1$ is divisible by $p^2$
as well.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  x=1.1cm,
  root/.style={circle, draw, fill=white, inner sep=0pt, minimum size=6pt},
  ladder/.style={root},
  target/.style={rectangle, draw, fill=black, inner sep=0pt, minimum size=5.5pt},
  brk/.style={thin}]
  \draw[thin] (-0.25,0) -- (2.3,0);
  \draw[thin] (3.0,0) -- (6.1,0);
  \draw[thin, -{Stealth[length=2mm]}] (6.8,0) -- (10.0,0) node[right] {$t$};
  \foreach \x in {2.3,3.0,6.1,6.8} {\draw[brk] (\x-0.08,-0.12) -- (\x+0.08,0.12);}
  \node at (2.65,0) {$\cdots$};
  \node at (6.45,0) {$\cdots$};
  \node[target, label={[font=\scriptsize, xshift=-7pt]left:{$\pm U_n = g_n(1-n)$}}] (pn) at (0,0) {};
  \node[ladder] at (0.9,0) {};
  \node[ladder] at (1.8,0) {};
  \node[ladder] at (3.6,0) {};
  \node[ladder, minimum size=7.5pt, very thick] (pm) at (4.5,0) {};
  \node[ladder] at (5.4,0) {};
  \node[ladder] at (7.3,0) {};
  \node[ladder] at (8.2,0) {};
  \node[root] (p0) at (9.1,0) {};
  \foreach \x in {0.9,1.8,3.6,4.5,5.4,7.3,8.2} {\fill (\x,0) circle (1.5pt);}
  \foreach \x/\l in {0/{1-n}, 0.9/{2-n}, 1.8/{3-n}, 4.5/{1-m}, 7.3/{-2}, 8.2/{-1}, 9.1/{0}}
    {\node[below=3pt] at (\x,0) {$\l$};}
  \draw[decorate, decoration={brace, amplitude=5pt}, thin] (0.8,0.25) -- node[above=5pt, align=center, font=\scriptsize]
    {forced roots $0, -1, \dots, -(n-2)$ of $j_n$ (Lemma~\ref{lem:2.3});\\
     ladder values $g_n(-k)$ at $t = -k$, $1 \le k \le n-2$} (9.2,0.25);
  \node[align=left, font=\scriptsize, anchor=west] (van) at (6.2,-1.05)
    {modulo $p$, $g_n$ vanishes to order\\ at least $m-1$ at $t \equiv 1-m$ (Corollary~\ref{cor:3.2})};
  \draw[-{Stealth[length=1.6mm]}, thin] (van.west) to[out=180, in=-30] ($(pm)+(0.42,-0.3)$);
  \draw[-{Stealth[length=2mm]}, thick] ($(pm)+(-0.1,-0.5)$) to[out=-150, in=-30]
    node[midway, below, inner sep=2pt] {step $-p$} ($(pn)+(0.1,-0.5)$);
  \node[align=center, font=\scriptsize] at (2.25,-2.0)
    {$1-n = 1-m-p$; Taylor expansion at $1-m$ (Proposition~\ref{prop:4.1}):\\
     $g_n(1-n) \equiv g_n(1-m) \pmod{p^2}$ for $m \ge 3$};
\end{tikzpicture}
\caption{The ladder values of $g_n$ for $n = p + m$ (schematic; rings mark the forced roots of $j_n$, dots the ladder values). Modulo $p$ the points $1-n$ and $1-m$ coincide, and $g_n$ vanishes there to order at least $m-1$; for $m \ge 3$ the Taylor expansion over the step of length $p$ gives $g_n(1-n) \equiv g_n(1-m) \pmod{p^2}$.}
\label{fig:ladder}
\end{figure}

For $n = p + m$ with $2 \le m < p$ one has $v_p(n!\,(n-1)!) = 2$, where $v_p(x)$ is the exponent of the largest power of $p$ dividing $x$. By Lemma~\ref{lem:2.4} and Corollary~\ref{cor:3.2},
$D_n$ (for even $n$) is divisible by $p^3$, and it is divisible by exactly $p^3$ if and only if
$g_n(1-n) \not\equiv 0 \pmod{p^2}$. For $m \ge 3$ this is the condition $g_n(1-m) \not\equiv 0 \pmod{p^2}$ on a ladder
value. The question has moved from the point $1-n$, where nothing is known, to a point where only few factors of the
determinant power are involved: by Lemma~\ref{lem:2.2}, $j_n$ near $t = -k$ is governed by $\det(I-X)^k$, and
Lemma~\ref{lem:5.1} below writes the ladder value $g_n(-k)$, through $j_n'(-k)$, as a sum over $k$ partial
derangements. For $m = 3$ there are two. (For $m = 2$ the Taylor expansion has one more term; this case is treated in
Appendix~\ref{sec:A}.)

\section{Ladder values}\label{sec:5}

This section computes $g_n(-2)$ in closed form (the simpler value $g_n(-1)$, needed only for $n = p+2$, is computed in
Appendix~\ref{sec:A}). The first two lemmas express a ladder value as a sum over
$k$ partial derangements of a determinant; they use only classical results. Lemma~\ref{lem:5.3} expands the
determinant into forests and is used for $k = 1$ in Appendix~\ref{sec:A}. Lemma~\ref{lem:5.4}, an elementary sign
cancellation, reduces these sums to a short list of configurations.

\subsection{Ladder values as sums of determinants}

For partial derangements $\sigma_1, \dots, \sigma_k$ that are pairwise arc-disjoint, let $F = \sigma_1 \cup \dots \cup
\sigma_k$ and let $d_v$ be the number of $i$ with $v \in S_{\sigma_i}$, so that $d_v$ is the out-degree (and the
in-degree) of $v$ in $F$. For a directed multigraph $F$ on $V$ let $L_F = D_F - A_F$ be its Laplacian, where $D_F$ is
the diagonal matrix of the out-degrees and $A_F$ the adjacency matrix (with multiplicities), and for a directed graph $G$
let $t(G)$ be the number of spanning arborescences of $G$ oriented towards a fixed vertex. Put
\[
  \lambda(d) = \prod_{i=1}^{d} \frac{1}{n-1-i}, \qquad\text{so } \lambda(0) = 1,\ \lambda(1) = \frac{1}{n-2},\
  \lambda(2) = \frac{1}{(n-2)(n-3)} .
\]

\begin{lemma}\label{lem:5.1}
Let $0 \le k \le n-2$. Then
\[
  g_n(-k) = \frac{(-1)^k\, ((n-2)!)^n}{n^2\, k!\, (n-2-k)!}\; S_n^{(k)}
\]
with
\[
  S_n^{(k)} = \sum_{(\sigma_1, \dots, \sigma_k)} \prod_{i=1}^k (-1)^{c(\sigma_i)} \prod_{v \in V} \lambda(d_v)\,
  \det(nI - L_F),
\]
where the sum runs over all $k$-tuples of pairwise arc-disjoint partial derangements of $V$.
\end{lemma}

\begin{proof}
Since $t = -k$ is a simple root of $t(t+1)\cdots(t+n-2)$, one has $g_n(-k) = j_n'(-k)/\prod_{i \ne k}(i-k)$, with
$i$ running over $0, \dots, n-2$, and $\prod_{i \ne k}(i - k) = (-1)^k k!\,(n-2-k)!$. In the ring $R$ of
Section~\ref{sec:2}, $\det(I-X)^{-t} = \exp(-t \log \det(I - X))$, so by the proof of Lemma~\ref{lem:2.2}, which gives
$j_n(t) = [x^E] \exp\bigl(t \sum_H \mathrm{ec}(H) x^H\bigr)$,
\[
  j_n'(-k) = [x^E]\Bigl(\det(I-X)^k \cdot \sum_H \mathrm{ec}(H)\, x^H\Bigr) .
\]
Expanding the $k$ factors by \eqref{eq:2.2}, a term survives if and only if the $k$ partial derangements are pairwise
arc-disjoint and the complement $E \setminus F$ is one of the sets $H$. The complement is Eulerian, and if it is not
connected, its number of Eulerian circuits is $0$. Hence
$j_n'(-k) = \sum \prod_i (-1)^{c(\sigma_i)}\, \mathrm{ec}(K_n^* - F)$. Every vertex has out-degree
$n-1-d_v \ge n-1-k \ge 1$ in $K_n^* - F$, and by the BEST theorem \cite[Theorem~6 and (6.4)]{BEST},
$\mathrm{ec}(K_n^* - F) = t(K_n^* - F) \prod_v (n-2-d_v)!$, and $t(K_n^* - F)$ does not depend on the chosen vertex
(it is $0$ if $K_n^* - F$ is not connected, so the formula also covers that case). Finally
$\prod_v (n-2-d_v)! = ((n-2)!)^n \prod_v \lambda(d_v)$, and Lemma~\ref{lem:5.2} gives
$t(K_n^* - F) = \det(nI - L_F)/n^2$.
\end{proof}

\begin{lemma}\label{lem:5.2}
For every Eulerian graph $F \subseteq K_n^*$, $t(K_n^* - F) = \det(nI - L_F)/n^2$.
\end{lemma}

\begin{proof}
Let $G = K_n^* - F$ and $L_G$ its Laplacian. The Laplacian of $K_n^*$ is $nI - J$, so $L_G = nI - J - L_F$. Since $G$
is Eulerian, $L_G$ has zero row sums and zero column sums. Hence $\det L_G = 0$, and $L_G \adj(L_G) = \adj(L_G) L_G = 0$.
If $L_G$ has rank $n-1$, its kernel and its left kernel are spanned by $\mathbf 1$, so the columns and the rows of
$\adj(L_G)$ are constant; otherwise $\adj(L_G) = 0$. In both cases all cofactors of $L_G$ are equal. By the matrix-tree theorem for directed graphs \cite[Theorem~7]{BEST} the diagonal cofactors are
$t(G)$, so the adjugate of $L_G$ is $t(G)\,J$. With $J = \mathbf 1 \mathbf 1^T$ the matrix determinant lemma, in the
form $\det(A + \mathbf u \mathbf v^T) = \det A + \mathbf v^T \adj(A)\, \mathbf u$ valid for every square $A$, gives
$\det(L_G + J) = 0 + \mathbf 1^T \adj(L_G)\, \mathbf 1 = n^2\, t(G)$. Here
$L_G + J = nI - L_F$.
\end{proof}

The determinant $\det(nI - L_F)$ couples the $k$ partial derangements. For $k = 1$ the next lemma, a signed form of
the matrix-forest theorem (see \cite[(2)]{Chaiken} for the general all-minors version), makes it a sum of local terms; for
$k = 2$ the Leibniz formula is used instead (proof of Theorem~\ref{thm:5.5}). A
\emph{forest} in a directed multigraph $F$ is a set $\Phi$ of arcs of $F$ with at most one arc leaving each vertex and no
directed cycle.

\begin{lemma}\label{lem:5.3}
For every directed multigraph $F$ on $V$ without loops and every number $c$,
\[
  \det(cI - L_F) = \sum_{\Phi} (-1)^{|\Phi|}\, c^{\,n - |\Phi|},
\]
the sum over all forests $\Phi$ of $F$ (parallel arcs are distinguished).
\end{lemma}

\begin{proof}
Row $v$ of $cI - L_F$ is $c e_v - \sum_{(v,w) \in F} (e_v - e_w)$, where $e_v$ is the unit row vector. Expanding the
determinant by multilinearity in the rows, each vertex $v$ chooses either $c e_v$ or one arc $(v,w)$ of $F$ with the row
$e_w - e_v$. The chosen arcs form a set $\Phi$ with at most one arc leaving each vertex. If $\Phi$ contains a directed
cycle, the rows of its vertices sum to $0$, and the determinant vanishes. Otherwise order the vertices so that every
chosen arc points to an earlier vertex; then the matrix is triangular with diagonal entries $c$ (unchosen vertices)
and $-1$ (chosen vertices), and the determinant is $(-1)^{|\Phi|} c^{n - |\Phi|}$.
\end{proof}

\subsection{Sign cancellation in sums over partial derangements}

The following lemma is the source of all simplifications below. It evaluates a weighted sum over all partial
derangements that contain a prescribed set of arcs, and it shows that the sum vanishes as soon as two paths are
prescribed. Each vertex $v$ carries two weights, $w_1(v)$ if the partial derangement moves $v$ and $w_0(v)$ if it fixes
$v$.

\begin{lemma}\label{lem:5.4}
Let $P$ be a set of arcs of $K_n^*$ forming vertex-disjoint directed paths and cycles, with $q$ paths, $c(P)$ cycles and
vertex set $V(P)$, and let $w_0, w_1$ be weights on $V$. The sum
\[
  \Lambda_w(P) := \sum_{\sigma \supseteq P} (-1)^{c(\sigma)} \prod_{v \in S_\sigma} w_1(v) \prod_{v \notin S_\sigma}
  w_0(v),
\]
where $\sigma$ runs over the partial derangements of $V$ containing $P$, satisfies
\[
  \Lambda_w(P) = (-1)^{c(P) + q} \prod_{v \in V(P)} w_1(v) \cdot
  \begin{cases}
    \prod_{v \in R} \omega(v) - \sum_{u \in R} w_1(u) \prod_{v \in R \setminus \{u\}} \omega(v)
    & \text{if } q = 0, \\
    \prod_{v \in R} \omega(v) & \text{if } q = 1, \\
    0 & \text{if } q \ge 2,
  \end{cases}
\]
where $R = V \setminus V(P)$ and $\omega(v) = w_0(v) + w_1(v)$.
If two arcs of a set $P$ of arcs leave the same vertex or enter the same vertex, the sum over $\sigma \supseteq P$ is
empty.
\end{lemma}

\begin{proof}
Every vertex of $V(P)$ lies in $S_\sigma$, and the cycles of $P$ are cycles of $\sigma$. Contract each path of $P$, from
its first vertex to its last, to a single element. Then $\sigma$ corresponds to a permutation $\pi$ of the set $Y$ of the
$q$ contracted paths and the vertices outside $V(P)$: $\pi(y)$ is the element of $Y$ that contains $\sigma$ of the last
vertex of $y$, and conversely $\sigma$ is determined by $\pi$ and $P$. A fixed point of $\pi$ is a vertex outside
$S_\sigma$, or a path closed into a cycle of $\sigma$. Each cycle of $\pi$ that is not a fixed vertex corresponds to a
cycle of $\sigma$. Give the
elements of $Y$ the weights $f(u) = w_1(u)$ for vertices and $f = 1$ for paths (the factors $w_1$ of the path vertices
are taken out in front). Then $(-1)^{c(\sigma)} \prod_v w(v) = (-1)^{c(P)} \prod_{v \in V(P)} w_1(v) \prod_C \mathrm{wt}(C)$ over the cycles $C$ of
$\pi$, where the weight $\mathrm{wt}(C)$ is $-\prod_{y \in C} f(y)$, except for fixed points: a
fixed vertex $u$ has weight $w_0(u) = -w_1(u) + \omega(u)$, and a fixed path has weight $-1$. Hence the weight of
every cycle is $-\prod_{y \in C} f(y)$ plus a correction $r(y)$ for fixed points, with $r(u) = \omega(u)$ for
vertices and $r = 0$ for paths. Expanding the product of the corrections,
\[
  \Lambda_w(P) = (-1)^{c(P)} \prod_{v \in V(P)} w_1(v) \sum_{A \subseteq Y} \prod_{y \in A} r(y) \prod_{y \notin A} f(y)
  \sum_{\pi \in \operatorname{Sym}(Y \setminus A)} (-1)^{c(\pi)} .
\]
Here $c(\pi)$ counts all cycles of $\pi$, fixed points included, so the inner sum is the value of
$x(x+1)\cdots(x+N-1)$ at $x = -1$, that is, $(-1)\cdot 0 \cdot 1 \cdots (N-2)$ for $N = |Y \setminus A|$, that is, $1$ for $N = 0$, $-1$ for $N = 1$
and $0$ for $N \ge 2$. Paths have $r = 0$ and must lie outside $A$, so $q \ge 2$ gives $0$. For $q = 1$ the only term is
$Y \setminus A = \{\text{the path}\}$. For $q = 0$ one gets the term $A = Y$ and the terms with one vertex outside $A$.
The last statement is clear, since a partial derangement has one arc leaving and one arc entering each moved vertex.
\end{proof}

It is convenient to read the bracket as a sum over \emph{marks}. For $q = 0$ a layer may carry no mark or one mark on
a vertex $u \notin V(P)$; for $q = 1$ it carries no mark. Every vertex then has a \emph{layer factor}: $w_1(v)$ on
$V(P)$, $\omega(v)$ off $V(P)$ and unmarked, and $-w_1(v)$ on the marked vertex. The bracket is the sum over the
allowed marks of the product of the layer factors off $V(P)$. With this reading, each prescribed path costs a factor
$-1$, and each layer carries at most one path or one mark.

For $k = 2$ the weight of a vertex depends on both partial derangements, and Lemma~\ref{lem:5.4} is applied in the
following form. A layer factor is a linear function of the pair $(w_0(v), w_1(v))$: write it as
$\varphi_v(0) w_0(v) + \varphi_v(1) w_1(v)$, so that $\varphi_v = (0, 1)$ on $V(P)$, $(1, 1)$ off $V(P)$ and unmarked,
and $(0, -1)$ on the marked vertex. Let $P$, $P'$ be two arc sets as in Lemma~\ref{lem:5.4} and let $h_v(s, t)$, for
$s, t \in \{0, 1\}$, be numbers. Then
\begin{equation}\label{eq:5.1}
  \sum_{\sigma \supseteq P,\ \tau \supseteq P'} (-1)^{c(\sigma) + c(\tau)} \prod_{v} h_v(s_v, t_v)
  = (-1)^{c(P) + q + c(P') + q'} \sum_{\mu, \mu'} \prod_v \psi_v,
\end{equation}
with $\psi_v = \sum_{s, t \in \{0, 1\}} \varphi_v(s)\, \varphi'_v(t)\, h_v(s, t)$, where $s_v = [v \in S_\sigma]$, $t_v = [v \in S_\tau]$, $\mu$ and $\mu'$ run over the allowed marks of the two layers,
and $\varphi$, $\varphi'$ are the coefficients of the layer factors of $(P, \mu)$ and $(P', \mu')$. Indeed, both sides
are linear in each of the functions $h_v$, so it suffices to take $h_v(s, t) = w_v(s)\, w'_v(t)$, and then the left side
is $\Lambda_w(P)\, \Lambda_{w'}(P')$.

\subsection{The value \texorpdfstring{$g_n(-2)$}{g\_n(-2)}}

For $k = 2$ Lemmas~\ref{lem:5.1}, \ref{lem:5.2} and~\ref{lem:5.4} lead to a generating function. Put
\[
  a = \frac{1}{n-2}, \quad \alpha = \frac{1}{n-3}, \quad \beta = \frac{1}{(n-2)(n-3)}, \quad
  x = \alpha z, \quad y = \beta z,
\]
so that $\alpha = a + \beta = (n-2)\beta$.

\begin{theorem}\label{thm:5.5}
For $n \ge 4$,
\[
  g_n(-2) = \frac{((n-2)!)^n}{2 n^2 (n-4)!}\, S_n, \qquad
  S_n = n!\,[z^n]\; e^{\frac{n(n-1)}{n-3} z}\, \frac{1-2y}{(1+x)^3}\, \mathcal D(z),
\]
where
\begin{align*}
  \mathcal D &= (1 + M + M' + C)^2 + J, \\
  M &= -nx + (n-1)y, \qquad M' = -\frac{xy}{1+x}, \qquad C = \frac{2y^2}{(1+x)(1-2y)}, \\
  J &= x - \frac{y^2}{(1+x)^2(1-2y)^2} - \frac{x^2}{1+x} .
\end{align*}
\end{theorem}

In the proof the determinant is expanded by the Leibniz formula; with the common arcs of $\sigma$ and $\tau$ this
gives disjoint cycles and paths on $V$, and each term of $\mathcal D$ is the contribution of one kind of these
components.

\begin{proof}
By Lemma~\ref{lem:5.1}, $S_n = S_n^{(2)}$ is the sum over arc-disjoint pairs $(\sigma, \tau)$ of the terms
\[
  (-1)^{c(\sigma)+c(\tau)} \prod_v \lambda(d_v) \det(nI - L_F), \qquad F = \sigma \cup \tau .
\]

\emph{Step 1: the Leibniz expansion.} For arc-disjoint $\sigma, \tau$, the matrix $nI - L_F$ has the diagonal entries
$n - d_v$ and the off-diagonal entries $[\sigma(v) = w] + [\tau(v) = w]$. By the Leibniz formula,
$\det(nI - L_F) = \sum_\pi \sgn\pi \prod_v (nI - L_F)_{v, \pi(v)}$, the sum over all permutations $\pi$
of $V$. For a vertex moved by $\pi$, expand the factor $[\sigma(v) = \pi(v)] + [\tau(v) = \pi(v)]$ by choosing whether the
arc $(v, \pi(v))$ is used by $\sigma$ or by $\tau$; let $B \subseteq S_\pi$ be the set of vertices whose $\pi$-arc is used
by $\sigma$. Put $s_v = [v \in S_\sigma]$ and $t_v = [v \in S_\tau]$, so $d_v = s_v + t_v$, and
\[
  h_v(s, t) = \lambda(s + t)\,(n - s - t) \quad\text{if } \pi(v) = v, \qquad h_v(s, t) = \lambda(s + t) \quad\text{if }
  \pi(v) \ne v .
\]

\emph{Step 2: disjointness.} Write $\pi|_X$ for the set of arcs $(v, \pi(v))$, $v \in X$. For all pairs
$(\sigma, \tau)$ define
\[
  T(\sigma, \tau) = (-1)^{c(\sigma)+c(\tau)} \sum_{\pi, B} \sgn\pi \prod_v h_v(s_v, t_v),
\]
the sum over the pairs $(\pi, B)$ with $\pi|_B \subseteq \sigma$ and $\pi|_{S_\pi \setminus B} \subseteq \tau$; for
arc-disjoint pairs $T(\sigma, \tau)$ is the term of $S_n$. Multiply it by
$\sum_E (-1)^{|E|}$ over the sets $E$ of arcs common to $\sigma$ and $\tau$; this factor is $1$ if the pair is
arc-disjoint and $0$ otherwise. Exchanging the order of summation,
\[
  S_n = \sum_{E, \pi, B} (-1)^{|E|} \sgn\pi \sum_{\sigma \supseteq P_\sigma,\ \tau \supseteq P_\tau}
  (-1)^{c(\sigma)+c(\tau)} \prod_v h_v(s_v, t_v),
\]
where $P_\sigma = E \cup \pi|_B$ and $P_\tau = E \cup \pi|_{S_\pi \setminus B}$.

\emph{Step 3: the common arcs.} If an arc of $E$ has an end in $S_\pi$ and is not an arc of $\pi$, then $P_\sigma$ or
$P_\tau$ has two arcs leaving or entering the same vertex, and the inner sum is empty by Lemma~\ref{lem:5.4}. Hence
$E = \pi|_D \cup E_0$, where $D \subseteq S_\pi$ and $E_0$ is a set of arcs between fixed points of $\pi$, and $E$ determines
$(D, E_0)$; for the inner sum not to vanish, $E_0$ consists of vertex-disjoint paths and cycles, and then so do
$P_\sigma$ and $P_\tau$, since the arcs of $\pi$ form disjoint cycles on $S_\pi$. For $v \in D$ the arc $(v, \pi(v))$ lies in
$P_\sigma$ and in $P_\tau$ whether or not $v \in B$, so the two choices give the same term: a factor $2$ for each
$v \in D$.

\emph{Local weights.} By \eqref{eq:5.1}, the inner sum is $(-1)^{c(P_\sigma) + q_\sigma + c(P_\tau) + q_\tau}$ times a
sum over marks of $\prod_v \psi_v$. Call the \emph{status} of a vertex in a layer $\mathsf A$ (in $V(P)$),
$\mathsf N$ (outside $V(P)$, unmarked) or $\mathsf K$ (marked). The vertex factors $h_v$ take the values
$h_v(0,0) = n$, $h_v(1,0) = h_v(0,1) = a(n-1)$, $h_v(1,1) = \alpha$ if $\pi(v) = v$, and $1$, $a$, $\beta$ if
$\pi(v) \ne v$. A vertex moved by $\pi$ lies in $V(P_\sigma)$ or in $V(P_\tau)$, since its $\pi$-arc lies in one of them,
and a vertex fixed by $\pi$ lies in both or in neither. With $\alpha = a + \beta$ one gets the local factors
\begin{center}
\begin{tabular}{lll}
\hline
vertex & statuses in the two layers & $\psi_v$ \\
\hline
fixed by $\pi$ & $(\mathsf N, \mathsf N)$ & $n + 2a(n-1) + \alpha$ \\
fixed by $\pi$ & $(\mathsf K, \mathsf N)$ or $(\mathsf N, \mathsf K)$ & $-\bigl(a(n-1) + \alpha\bigr)$ \\
fixed by $\pi$ & $(\mathsf K, \mathsf K)$ or $(\mathsf A, \mathsf A)$ & $\alpha$ \\
moved by $\pi$ & $(\mathsf A, \mathsf A)$ & $\beta$ \\
moved by $\pi$ & $(\mathsf A, \mathsf N)$ or $(\mathsf N, \mathsf A)$ & $\alpha$ \\
moved by $\pi$ & $(\mathsf A, \mathsf K)$ or $(\mathsf K, \mathsf A)$ & $-\beta$ \\
\hline
\end{tabular}
\end{center}
Altogether,
\begin{equation}\label{eq:5.2}
  S_n = \sum_{\pi, B, D, E_0} \sgn\pi\, (-2)^{|D|} (-1)^{|E_0|}
  (-1)^{c(P_\sigma) + q_\sigma + c(P_\tau) + q_\tau} \sum_{\mu_\sigma, \mu_\tau} \prod_v \psi_v ,
\end{equation}
where $B$ now runs over the subsets of $S_\pi \setminus D$.

\emph{The exponential formula.} The cycles of $\pi$ and the components of $E_0$ (paths, cycles and isolated vertices
fixed by $\pi$) partition $V$, and the summand of \eqref{eq:5.2} is a product over these components, except for the
condition that each layer carries in total at most one path start or mark. Introduce variables $\varepsilon$ and
$\varepsilon'$ with $\varepsilon^2 = \varepsilon'^2 = 0$, and give each path start and each mark of the layer of $\sigma$
the factor $\varepsilon$, and those of $\tau$ the factor $\varepsilon'$. Then \eqref{eq:5.2} is the sum of the
coefficients of $1$, $\varepsilon$, $\varepsilon'$, $\varepsilon\varepsilon'$ in the unrestricted sum. A configuration
$(\pi, B, D, E_0, \mu_\sigma, \mu_\tau)$ is the same as a set partition of $V$ together with one connected structure on
each block, and its weight is the product of the weights of the structures. Giving each vertex the factor $z$, the
exponential formula for labelled structures, which holds for weights in any commutative $\Q$-algebra, shows that
$S_n/n!$ is the coefficient of $z^n$ in
\[
  \exp\bigl(F + (\varepsilon + \varepsilon')\Gamma + \varepsilon\varepsilon' J\bigr)
  = e^F \bigl(1 + (\varepsilon + \varepsilon')\Gamma + \varepsilon\varepsilon'(\Gamma^2 + J)\bigr),
\]
where $F$, $\varepsilon\Gamma$ and $\varepsilon\varepsilon' J$ are the exponential generating functions of the
components without path start and mark, with the path start or the mark of the layer of $\sigma$ only, and with both
(by the symmetry between $\sigma$ and $\tau$, the components of the layer of $\tau$ give $\varepsilon'\Gamma$). The sum
of the four coefficients is $e^F\bigl((1 + \Gamma)^2 + J\bigr)$. Section~\ref{sec:5.4} lists the components and shows
that $e^F = e^{n(n-1)z/(n-3)}(1-2y)/(1+x)^3$, $\Gamma = M + M' + C$ and that $J$ is as stated.
\end{proof}

I checked the theorem independently: it gives the values
\[
  g_4(-2) = 24, \quad g_5(-2) = 23976, \quad g_6(-2) = 1185546240, \quad g_7(-2) = 4575483936000000,
\]
which agree with the polynomials $g_n$ computed by a transfer-matrix method for $n \le 10$ and with a direct
evaluation of the sum in Lemma~\ref{lem:5.1} over all pairs $(\sigma, \tau)$ for $n \le 12$ (Section~\ref{sec:comp}). The
direct evaluation does not use Lemma~\ref{lem:5.4} or the classification.

\subsection{The components in the proof of Theorem~\ref{thm:5.5}}\label{sec:5.4}

This subsection completes the proof of Theorem~\ref{thm:5.5}. Each vertex carries the factor $z$, so a vertex with local
factor $\alpha$ or $\beta$ contributes $x$ or $y$. On a cycle of $\pi$ of length $l$, write the letter $\sigma$ at a
vertex $v \in B$, the letter $\tau$ at $v \in S_\pi \setminus (B \cup D)$ and the letter $\mathsf b$ at $v \in D$; reading
the letters along the cycle gives a cyclic word. The arcs of $P_\sigma$ on the cycle are those at the letters $\sigma$
and $\mathsf b$, and those of $P_\tau$ are at $\tau$ and $\mathsf b$. Hence the cycle is a cycle of $P_\sigma$ if it
has no letter $\tau$, and otherwise each maximal block of letters $\sigma$ and $\mathsf b$ is a path of $P_\sigma$;
similarly for $\tau$. A vertex of the cycle lies in $V(P_\sigma)$ if its own letter or the letter of its predecessor is
$\sigma$ or $\mathsf b$. The signs are $(-1)^{l-1}$ from $\sgn\pi$, $-2$ for each letter $\mathsf b$,
$-1$ for each cycle of $P_\sigma$ or $P_\tau$, $-1$ for each path and $-1$ for each arc of $E_0$. A connected structure on
$l$ labelled vertices contributes its weight divided by $l!$ to the exponential generating function. A cycle of length
$l$ has $(l-1)!$ cyclic orders of its vertices; a cyclic word without rotational symmetry can be placed in $l$ ways, so
it has $l!$ labelled versions, and a word with all letters equal has $(l-1)!$. A non-constant word with a rotational
symmetry repeats each of its blocks, so it carries two paths of one layer and contributes $0$; the surviving
non-constant words below have no rotational symmetry. A path of $E_0$ on $k+1$ vertices has $(k+1)!$ labelled
versions.

\paragraph{Components without path start and mark.}
A cycle of $\pi$ that contains both letters $\sigma$ and $\tau$ carries a path of each layer, and a cycle with letters
$\sigma$ and $\mathsf b$ only, both present, carries a path of $\tau$. The components without path start and mark
are:
\begin{itemize}
\item a vertex fixed by $\pi$ outside $E_0$, statuses $(\mathsf N, \mathsf N)$: $(n + 2a(n-1) + \alpha)z$;
\item a cycle of $\pi$ with all letters $\sigma$ (or all $\tau$): a cycle of $P_\sigma$, statuses
  $(\mathsf A, \mathsf N)$, weight $(-1)^{l-1}(-1)\alpha^l$, so $\sum_{l \ge 2} (-x)^l/l$ each;
\item a cycle of $\pi$ with all letters $\mathsf b$: a cycle of both layers, statuses $(\mathsf A, \mathsf A)$, weight
  $(-1)^{l-1} (-2)^l \beta^l$, so $-\sum_{l \ge 2} (2y)^l/l$;
\item a cycle of $E_0$ of length $l \ge 2$: statuses $(\mathsf A, \mathsf A)$ at fixed points, weight
  $(-1)^l \alpha^l$, so $\sum_{l \ge 2} (-x)^l/l$.
\end{itemize}
Hence
\[
  e^F = \exp\Bigl((n + 2a(n-1) + \alpha) z + 3\sum_{l \ge 2} \frac{(-x)^l}{l} - \sum_{l \ge 2} \frac{(2y)^l}{l}\Bigr)
  = e^{(n + 2a(n-1) + 4\alpha + 2\beta) z}\, \frac{1-2y}{(1+x)^3}
\]
and $n + 2a(n-1) + 4\alpha + 2\beta = n(n-1)/(n-3)$.

\paragraph{Components with the path start or the mark of one layer.}
Take the layer of $\sigma$. A mark of $\sigma$ sits on a vertex outside $V(P_\sigma)$, that is, on a vertex fixed by
$\pi$ outside $E_0$, or on a cycle of $\pi$ with all letters $\tau$: a mark is only allowed when the layer has no path,
and a cycle with a letter $\sigma$ or $\mathsf b$ either lies in $V(P_\sigma)$ or carries a path of $\sigma$. A path of
$\sigma$ alone lies on a cycle of $\pi$ with letters $\tau$ and $\mathsf b$ only. This gives three kinds:
\begin{itemize}
\item a marked fixed vertex, statuses $(\mathsf K, \mathsf N)$: $-(a(n-1) + \alpha) z = -nx + (n-1)y = M$;
\item a cycle $\tau^l$ with one marked vertex: the mark replaces one factor $\alpha$ by $-\beta$, with $l$ choices of
  the vertex; the signs are $(-1)^{l-1}$, $-1$ for the cycle of $P_\tau$ and $-1$ from $-\beta$, so $\sum_{l \ge 2} (-1)^{l-1} \alpha^{l-1}\beta z^l = \sum_{l \ge 2} y(-x)^{l-1} = M'$;
\item a cycle $\tau^c \mathsf b^i$ ($i, c \ge 1$): a cycle of $P_\tau$ whose $\mathsf b$-block is the path of $\sigma$.
  The $i + 1$ vertices of this path lie in both $V(P)$, the other $c - 1$ vertices only in $V(P_\tau)$. The signs are
  $(-1)^{i+c-1}$, $(-2)^i$, $-1$ for the cycle and $-1$ for the path, so the contribution is
  $\sum_{i, c \ge 1} (-1)^{c-1} 2^i \beta^{i+1} \alpha^{c-1} z^{i+c} = \sum_{i, c \ge 1} y(2y)^i(-x)^{c-1} = C$.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,
  ls/.style={-{Stealth[length=1.6mm]}, semithick, blue!70!black},
  lt/.style={-{Stealth[length=1.6mm]}, semithick, dashed, orange!80!black},
  lb/.style={-{Stealth[length=1.6mm]}, very thick, black},
  both/.style={circle, fill=black, inner sep=1.4pt},
  one/.style={circle, draw=black, fill=white, inner sep=1.4pt}]
  \def\R{1.3}
  \foreach \k/\st/\lab in {0/ls/\sigma, 1/ls/\sigma, 2/lb/\mathsf b, 3/lt/\tau, 4/lt/\tau, 5/lt/\tau, 6/lb/\mathsf b, 7/lb/\mathsf b} {
    \draw[\st] ({90-45*\k-4}:\R) arc[start angle={90-45*\k-4}, end angle={90-45*(\k+1)+4}, radius=\R];
    \node at ({90-45*\k-22.5}:{\R+0.3}) {$\lab$};
  }
  \foreach \k/\s in {0/both, 1/one, 2/both, 3/both, 4/one, 5/one, 6/both, 7/both}
    {\node[\s] at ({90-45*\k}:\R) {};}
  \draw[blue!70!black, thin, {Bar[width=4pt]}-{Bar[width=4pt]}] (180:{\R+0.75}) arc[start angle=180, end angle=-45, radius={\R+0.75}];
  \node[blue!70!black, anchor=west] at (40:{\R+0.95}) {path of $\sigma$: $\mathsf b^2 \sigma^2 \mathsf b$};
  \draw[orange!80!black, thin, {Bar[width=4pt]}-{Bar[width=4pt]}] (0:{\R-0.5}) arc[start angle=0, end angle=-270, radius={\R-0.5}];
  \node[orange!80!black] at (0,0) {\shortstack{path of $\tau$\\ $\mathsf b \tau^3 \mathsf b^2$}};
\end{tikzpicture}
\caption{A cycle of $\pi$ with the word $\sigma^2 \mathsf b\, \tau^3 \mathsf b^2$ ($a = 2$, $i = 1$, $c = 3$, $j = 2$), read
clockwise; each arc carries the letter of its tail. The arcs with letters $\sigma$ and $\mathsf b$ form the path of $\sigma$,
those with letters $\tau$ and $\mathsf b$ the path of $\tau$. The $i + j + 2 = 5$ filled vertices lie on both paths, the
other $a + c - 2 = 3$ on one.}
\label{fig:cycleword}
\end{figure}

\paragraph{Components with both layers.}
A component carries a path start or mark of each layer in three ways:
\begin{itemize}
\item a fixed vertex outside $E_0$ with both marks, statuses $(\mathsf K, \mathsf K)$: $\alpha z = x$;
\item a cycle of $\pi$ with both letters $\sigma$ and $\tau$. Its maximal blocks of letters $\sigma$ and
  $\mathsf b$ are paths of $\sigma$, and there is only one; so all letters $\sigma$ lie in one such block, and so do all
  letters $\tau$ in one block of letters $\tau$ and $\mathsf b$. A block of letters $\mathsf b$ between two letters
  $\sigma$ would be a second path of $\tau$, and symmetrically, so the letters $\sigma$, and the letters $\tau$, are
  contiguous. Hence the word is $\sigma^a \mathsf b^i \tau^c \mathsf b^j$ with
  $a, c \ge 1$, $i, j \ge 0$ (Figure~\ref{fig:cycleword}). The paths are the blocks
  $\mathsf b^j \sigma^a \mathsf b^i$ and $\mathsf b^i \tau^c \mathsf b^j$, so $i + j + 2$ vertices lie in both $V(P)$
  and $a + c - 2$ in one. The signs are $(-1)^{a+i+c+j-1}$, $(-2)^{i+j}$ and $(-1)^2$ for the two paths, so the
  contribution is
  $\sum (-1)^{a+c-1} 2^{i+j} \beta^{i+j+2} \alpha^{a+c-2} z^{a+i+c+j} = -y^2/\bigl((1+x)^2(1-2y)^2\bigr)$;
\item a path of $E_0$ with $k \ge 1$ arcs: a path of both layers on $k+1$ fixed points of $\pi$, statuses
  $(\mathsf A, \mathsf A)$, signs $(-1)^k$ and $(-1)^2$, so $\sum_{k \ge 1} x(-x)^k = -x^2/(1+x)$.
\end{itemize}
The sum is $J$. A component cannot carry two path starts or marks of the same layer, and the components above exhaust
the cycles of $\pi$ (by their words), the components of $E_0$ (isolated vertices, cycles, paths) and the possible
positions of marks. This completes the proof of Theorem~\ref{thm:5.5}.

\section{The second digit modulo \texorpdfstring{$p$}{p}}\label{sec:6}

This section reduces the formula of Section~\ref{sec:5} modulo $p^2$ for $n = p+3$ (the case $n = p+2$ is in
Appendix~\ref{sec:A}). The
falling factorials in the coefficient extraction contribute exactly one factor $p$ for all but a few indices, and
Fermat's and Wilson's theorems turn the remaining sum into a factorial sum. For a prime $p$ and an integer $c$ prime to
$p$ put
\[
  K_c(p) = \sum_{j=0}^{p-1} j!\, c^{-j} \pmod p .
\]
By Wilson's theorem, $j!\,(p-1-j)! \equiv (-1)^{j+1}$, so $K_c(p) \equiv -\sum_{i<p} (-c)^i/i!$, and since
$(p-1)!\sum_{i \le p-1} (y-1)^i/i!$ is the sum of $y^{\operatorname{fix}(\pi)}$ over $\pi \in S_{p-1}$, one also has
\[
  K_c(p) \equiv \sum_{\pi \in S_{p-1}} (1-c)^{\operatorname{fix}(\pi)} \pmod p .
\]
For $c = 1$ this is Kurepa's left factorial $!p$ \cite{Kurepa}.

\begin{theorem}\label{thm:6.1}
For every prime $p \ge 5$, $g_{p+3}(-2) \equiv 6p\,\bigl(4K_6(p) - 5\bigr) \pmod{p^2}$.
\end{theorem}

\begin{proof}
Let $n = p+3$; then $a = 1/(p+1)$, $\alpha = 1/p$, $\beta = 1/(p(p+1))$, and the exponent in Theorem~\ref{thm:5.5}
is $cz$ with $c = (p+2)(p+3)/p$. Let $H(z) = (1-2y)\,\mathcal D(z)/(1+x)^3$ and $h_j = [z^j]H$, so that
$S_n = \sum_{j=0}^{n} (n)_j\, c^{n-j} h_j$. Substitute $z = p\,w$. Then $x = w$, $y = w/(p+1)$ and $n = p+3$, so
$H(pw)$ is a power series in $w$ whose coefficients $\eta_j = p^j h_j$ are, after expanding $1/(1+w)$ and
$1/(1 - 2w/(p+1))$, polynomials with integer coefficients in $p$ and $1/(p+1)$; in particular they are $p$-integral, and
reducing modulo $p$ amounts to setting $p = 0$, so $\eta_j \equiv \eta_j^{(0)} \pmod p$, where $\eta_j^{(0)}$ are the
coefficients of the series $H_0(w)$ obtained by setting $p = 0$. A direct simplification of the formulas of
Theorem~\ref{thm:5.5} with $x = w$, $y = w$, $n = 3$ (the values at $p = 0$) gives
\[
  H_0(w) = -\frac{(2w-1)(4w^3+1)}{(1+w)^4} = -8 + \frac{36}{1+w} - \frac{60}{(1+w)^2} + \frac{42}{(1+w)^3}
  - \frac{9}{(1+w)^4} ;
\]
the pole at $w = 1/2$ cancels. Now
\[
  S_n = p^{-n} \Sigma, \qquad \Sigma = \sum_{j=0}^{n} (n)_j\, \bigl((p+2)(p+3)\bigr)^{n-j} \eta_j ,
\]
and by Theorem~\ref{thm:5.5}, $g_n(-2) = (p+1)^{p+3}((p-1)!)^{p+2}\, \Sigma / (2(p+3)^2)$, where the factor in front of
$\Sigma$ is a $p$-adic unit (as $p \nmid 18$) and, by Wilson's theorem and since $p+2$ is odd, is $\equiv -1/18 \pmod p$.

For $j \ge 4$ the falling factorial $(n)_j = (p+3)(p+2)(p+1)p(p-1)\cdots(p+4-j)$ contains exactly one factor $p$, with
quotient $\equiv 6(-1)^{j-4}(j-4)! \pmod p$, and $((p+2)(p+3))^{n-j} \equiv 6^{4-j}$. From the partial fractions,
$\eta_j^{(0)} = (-1)^j q(j)$ for $j \ge 1$, with
$q(j) = 36 - 60(j+1) + 21(j+1)(j+2) - \tfrac32 (j+1)(j+2)(j+3)$. Writing $i = j - 4$,
\[
  \frac{1}{p}\sum_{j \ge 4} (n)_j ((p+2)(p+3))^{n-j}\eta_j \equiv 6 \sum_{i=0}^{p-1} i!\, 6^{-i}\, q(i+4) \pmod p .
\]
Here $q(i+4) = 36 + 18(i+1) + 3(i+1)(i+2) - \tfrac32(i+1)(i+2)(i+3)$, and
$\sum_{i<p} i!\,6^{-i}(i+1)\cdots(i+r) \equiv 6^r\bigl(K_6(p) - \sum_{l<r} l!\,6^{-l}\bigr)$, since the terms with
$i + r \ge p$ vanish. This evaluates the sum to $6(-72 K_6(p) + 162) = -432K_6(p) + 972$.

For $j \le 3$ the factors are units. Using $\eta_0 = 1$, $\eta_1 = -2(p+3)$, $\eta_2 = (p+3)(p^2+8p+6)/(p+1)$,
$\eta_3 = -(p+3)(p+6)(3p+2)/(p+1)$ and $((p+2)(p+3))^{n-j} \equiv 6^{p-1}\, 6^{4-j}\bigl(1 + \tfrac{5}{6}(3-j)p\bigr)
\pmod{p^2}$ (since $(p+2)(p+3) = 6(1 + \tfrac56 p + \tfrac16 p^2)$ and $n - j = p + 3 - j$), the four terms are, up to the common factor $6^{p-1}$ and modulo $p^2$,
\[
  (1296 + 3240p) + (-3888 - 9072p) + (3888 + 9072p) + (-1296 - 3672p) = -432p .
\]
Since this is divisible by $p$, the factor $6^{p-1} \equiv 1 \pmod p$ may be dropped. Altogether
$\Sigma/p \equiv -432 - 432K_6(p) + 972 = 540 - 432K_6(p)$, and
$g_n(-2)/p \equiv -\tfrac{1}{18}(540 - 432K_6(p)) = 24K_6(p) - 30 = 6(4K_6(p) - 5) \pmod p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1.1}]
For $n = p+3$, Proposition~\ref{prop:4.1} and Theorem~\ref{thm:6.1} give
$g_n(1-n) \equiv 6p(4K_6(p) - 5) \pmod{p^2}$, and $U_n = -g_n(1-n)$ by Lemma~\ref{lem:2.4}, since $n$ is even. This
is the congruence of Theorem~\ref{thm:1.1}, and $D_n = n!(n-1)!\,U_n$ by Lemma~\ref{lem:2.4}(3). Since
$v_p(n!(n-1)!) = 2$ (Section~\ref{sec:4}) and $p \nmid 6$, the condition $4K_6(p) \not\equiv 5$ gives $v_p(D_n) = 3$; in
particular $D_n \ne 0$, and $L_n^e \ne L_n^o$ by Janssen's identity.
\end{proof}

As a check, $p = 5$ gives $K_6(5) \equiv \sum_{j<5} j! = 34 \equiv 4$ and $4K_6(5) - 5 \equiv 1$, so
$v_5(U_8) = 1$; and $p = 7$ gives $K_6(7) \equiv \sum_{j<7} (-1)^j j! = 620 \equiv 4$ and $4K_6(7) - 5 \equiv 4$, so
$v_7(U_{10}) = 1$. Both agree with the values $U_8 = 6210846720 = 2^{17}\cdot 3^6 \cdot 5 \cdot 13$ and
$U_{10} = -27369126116720640000$, which is divisible by $7$ exactly once.

\section{Full layers and the orders \texorpdfstring{$94$}{94} and \texorpdfstring{$118$}{118}}\label{sec:7}

For $n = p + m$ with $m \ge 3$, Proposition~\ref{prop:4.1} moves the second $p$-adic digit to the ladder value
$g_n(-k)$ with $k = m - 1$, and Lemma~\ref{lem:5.1} writes it as a sum over $k$ partial derangements. Section~\ref{sec:5}
evaluated this sum for $k \le 2$ by a classification of configurations, which becomes unmanageable for larger $k$. This
section shows that modulo $p^2$ the sum has a much simpler structure: only tuples of derangements that move every vertex
contribute, and their sum is a signed count of Latin rectangles. For even $k$ this count is a pairing of two powers in
an algebra with commuting and anticommuting variables (Theorem~\ref{thm:7.4}). For $k = 4$, that is $n = p + 5$, I
evaluated the pairing by computer, and this settles the orders $94 = 89 + 5$ and $118 = 113 + 5$.

\subsection{Reduction to full layers}

For $k \ge 0$, $N \ge 0$ and an integer $a$ let
\[
  A_k(N, a) = \sum_{(\sigma_1, \dots, \sigma_k)} \prod_{i=1}^k (-1)^{c(\sigma_i)}
  \det\bigl(aI + P_{\sigma_1} + \dots + P_{\sigma_k}\bigr),
\]
where the sum runs over the $k$-tuples of pairwise arc-disjoint derangements of $[N]$ (each $\sigma_i$ moves every
vertex) and $P_\sigma$ is the permutation matrix of $\sigma$; $A_k(0,a) = 1$ and $A_0(N,a) = a^N$. The determinants are polynomials in $a$ with integer coefficients, so $A_k(N,a) \in \Z[a]$.

\begin{lemma}\label{lem:7.1}
Let $p$ be a prime, $1 \le m < p$, $n = p + m$ and $k = m - 1$. Then
\[
  g_n(-k) \equiv \frac{(-1)^k\,((p-1)!)^{n-1}}{n^2\, k!}\, A_k(n, p+1) \pmod{p^2} .
\]
\end{lemma}

\begin{proof}
By the proof of Lemma~\ref{lem:5.1}, with $n - 2 - k = p - 1$,
\[
  g_n(-k) = \frac{(-1)^k}{k!\,(p-1)!} \sum_{(\sigma_1, \dots, \sigma_k)} w(\sigma_1, \dots, \sigma_k), \qquad
  w = \prod_i (-1)^{c(\sigma_i)}\, t(K_n^* - F) \prod_{v} (n-2-d_v)! ,
\]
where $t(K_n^* - F) = \det(nI - L_F)/n^2$ is an integer by Lemma~\ref{lem:5.2}. Call a vertex \emph{full} if $d_v = k$.
For a full vertex, $(n-2-d_v)! = (p-1)!$ is prime to $p$. For $d_v < k$ one has $p \le n - 2 - d_v \le p + k - 1 < 2p$, so
$(n-2-d_v)!$ is divisible by $p$. Hence tuples with two or more vertices that are not full contribute
$0$ modulo $p^2$.

Fix a vertex $u$ and let $T_u$ be the set of tuples in which $u$ is the only vertex that is not full. The weight $w$ is
invariant under relabelling the vertices, and a relabelling that fixes $u$ maps $T_u$ to itself, and $w/p$ is an integer on $T_u$. Let $Z$ be
a set of $p$ vertices not containing $u$ (possible since $n - 1 \ge p$), $\rho$ a cyclic permutation of $Z$ fixing
$W = [n] \setminus Z$ pointwise, and let $\rho$ act on $T_u$ by conjugation. Orbits have length $1$ or $p$, so
$\sum_{T_u} w/p$ is congruent modulo $p$ to the sum over the fixed tuples. Suppose $\rho\sigma_i\rho^{-1} = \sigma_i$
for all $i$. For $v \in W$, $\sigma_i(v) = \sigma_i(\rho v) = \rho\,\sigma_i(v)$, so $\sigma_i$ maps $W \cap S_{\sigma_i}$
into $W$. Now $|W| = n - p = k + 1$. Every $v \in W \setminus \{u\}$ is full, so $\sigma_1(v), \dots, \sigma_k(v)$ are
$k$ distinct elements of $W \setminus \{v\}$, which has $k$ elements; hence $\sigma_i(v) = u$ for exactly one $i$. Since
each $\sigma_i$ is injective, the $k$ vertices of $W \setminus \{u\}$ use $k$ different indices $i$. Hence $u$ is in the
image of every $\sigma_i$, at some $v \ne u$, so every $\sigma_i$ moves $u$ and $d_u = k$, a contradiction. There are no fixed tuples, and the tuples in $T_u$ contribute
$0$ modulo $p^2$.

It remains to sum over the tuples in which all vertices are full, that is, over $k$-tuples of pairwise arc-disjoint
derangements of $[n]$. For these $D_F = kI$, so $nI - L_F = (n-k)I + A_F = (p+1)I + A_F$ with
$A_F = P_{\sigma_1} + \dots + P_{\sigma_k}$, and $\prod_v (n-2-d_v)! = ((p-1)!)^n$. This gives the formula.
\end{proof}

For full derangements $(-1)^{c(\sigma)} = (-1)^N \sgn\sigma$, so for even $k$ the sign in $A_k(N,a)$ is
$\prod_i \sgn\sigma_i$. In this case the sum has a symmetric form. For $N \ge 0$ and $k \ge 0$ let $S_k(N)$ be the sum
of $\prod_{i=0}^{k+1} \sgn\pi_i$ over the tuples $(\pi_0, \pi_1, \dots, \pi_{k+1})$ of permutations of $[N]$ such that
for every $v \in [N]$ the values $\pi_1(v), \dots, \pi_{k+1}(v)$ are distinct and $\pi_0(v)$ is one of them. In other
words, $(\pi_1, \dots, \pi_{k+1})$ are the rows of a $(k+1) \times N$ Latin rectangle (written columnwise), and $\pi_0$ is
a permutation contained in its support. Figure~\ref{fig:rectangle} shows an example with $k = 2$ and $N = 4$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \begin{scope}
    \def\dw{0.48}
    \node[anchor=east] at (-0.05,0.22) {$v$}; \foreach \v in {1,...,4} {\node at ({(\v-0.5)*\dw},0.22) {$\v$};}
    \foreach \r/\name/\row in {1/{\pi_1}/{1,2,3,4}, 2/{\pi_2}/{2,3,4,1}, 3/{\pi_3}/{3,4,1,2}} {
      \node[anchor=east] at (-0.05,{-(\r-0.5)*\dw}) {$\name$};
      \foreach \x [count=\v] in \row {\node at ({(\v-0.5)*\dw},{-(\r-0.5)*\dw}) {$\x$};}
    }
    \foreach \v/\r in {1/1, 2/2, 3/2, 4/3}
      {\draw[very thick, fill=yellow!40, fill opacity=0.6] ({(\v-1)*\dw+0.03},{-(\r-1)*\dw-0.03}) rectangle +({\dw-0.06},{-\dw+0.06});}
    \foreach \r/\row in {1/{1,2,3,4}, 2/{2,3,4,1}, 3/{3,4,1,2}}
      {\foreach \x [count=\v] in \row {\node at ({(\v-0.5)*\dw},{-(\r-0.5)*\dw}) {$\x$};}}
    \draw[step=\dw, thin] (0,0) grid (4*\dw,-3*\dw);
    \draw[thick] (0,0) rectangle (4*\dw,-3*\dw);
    \node[anchor=east] at (-0.05,{-3.95*\dw}) {$\pi_0$};
    \foreach \x [count=\v] in {1,3,4,2} {
      \draw[very thick, fill=yellow!40] ({(\v-1)*\dw+0.03},{-3.45*\dw-0.03}) rectangle +({\dw-0.06},{-\dw+0.06});
      \node at ({(\v-0.5)*\dw},{-3.95*\dw}) {$\x$};
    }
  \end{scope}
\end{tikzpicture}
\caption{A Latin rectangle with rows $\pi_1, \pi_2, \pi_3$ and $N = 4$ columns, and a permutation $\pi_0$ with $\pi_0(v) \in \{\pi_1(v), \pi_2(v), \pi_3(v)\}$ for every $v$ (highlighted cells); the tuple $(\pi_0, \dots, \pi_3)$ is one of the tuples counted by $S_2(4)$.}
\label{fig:rectangle}
\end{figure}

\begin{lemma}\label{lem:7.2}
Let $k$ be even and $N \ge 0$.
\begin{enumerate}
\item $N!\,A_k(N,1) = S_k(N)$.
\item $\frac{\partial}{\partial a} A_k(N,a)\big|_{a=1} = \frac{N}{k+1}\, A_k(N,1)$.
\item $A_k(k+2, 1) = -(k+1)\, D_{k+2}/(k+2)!$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The matrix $I + P_{\sigma_1} + \dots + P_{\sigma_k}$ is a $(0,1)$-matrix, so its determinant is the sum of
$\sgn\pi_0$ over the permutations $\pi_0$ with $\pi_0(v) \in \{v, \sigma_1(v), \dots, \sigma_k(v)\}$ for all $v$. With
$\pi_1 = \mathrm{id}$ and $\pi_{i+1} = \sigma_i$ the summands of $A_k(N,1)$ are exactly the summands of $S_k(N)$ with
$\pi_1 = \mathrm{id}$, since the values $v, \sigma_1(v), \dots, \sigma_k(v)$ are distinct for all $v$ exactly when the
$\sigma_i$ are pairwise arc-disjoint derangements. For an arbitrary tuple in $S_k(N)$, replacing every $\pi_i$ by $\pi_i\pi_1^{-1}$ gives a tuple with
$\pi_1 = \mathrm{id}$ (the condition at $v$ becomes the condition at $\pi_1(v)$) and multiplies the sign by $(\sgn\pi_1)^{k+2} = 1$. This is a bijection between the tuples with a
given $\pi_1$ and those with $\pi_1 = \mathrm{id}$, for each of the $N!$ permutations $\pi_1$.

(2) Here $M = P_{\sigma_1} + \dots + P_{\sigma_k}$ has zero diagonal. Differentiating
\[
  \det(aI + M) = \sum_{\pi} \sgn\pi \prod_v \bigl(a[\pi(v) = v] + M_{v,\pi(v)}\bigr)
\]
at $a = 1$ gives the sum
of $\sgn\pi_0$ times the number of fixed points of $\pi_0$. Under the bijection of (1), the fixed points of $\pi_0\pi_1^{-1}$
correspond to the vertices $v$ with $\pi_0(v) = \pi_1(v)$. Hence $N!\,\partial_a A_k(N,1)$ is the signed sum of $N_1$ over
the tuples of $S_k(N)$, where $N_i$ is the number of $v$ with $\pi_0(v) = \pi_i(v)$. Exchanging $\pi_1$ and $\pi_i$ is a
sign-preserving bijection on these tuples, so the signed sums of $N_1, \dots, N_{k+1}$ agree, and
$N_1 + \dots + N_{k+1} = N$ for every tuple.

(3) For $N = k+2$, for every $v$ one of the $N$ values is missing among $\pi_1(v), \dots, \pi_{k+1}(v)$; call it
$\pi_{k+2}(v)$. Every value is taken exactly once by each of $\pi_1, \dots, \pi_{k+1}$, hence missed for exactly one $v$, so
$\pi_{k+2}$ is a permutation and $(\pi_1, \dots, \pi_{k+2})$ is a Latin square of order $k+2$ in the sense of
Section~\ref{sec:2}. The sum over $\pi_0$ is $\det(J - P_{\pi_{k+2}}) = \det(J - I)\sgn\pi_{k+2} = -(k+1)\sgn\pi_{k+2}$.
Hence $S_k(k+2) = -(k+1) D_{k+2}$, and (1) gives the claim.
\end{proof}

\begin{corollary}\label{cor:7.3}
Let $p$ be a prime, $m$ odd with $3 \le m < p$, $n = p + m$, and $A = A_{m-1}(n, 1)$. Then $p \mid A$ and
\[
  \frac{U_n}{p} \equiv \frac{1}{m^2 (m-1)!}\,\frac{A}{p}, \qquad
  \frac{D_n}{p^3} \equiv \frac{(m-1)!}{m}\,\frac{A}{p} \pmod p .
\]
In particular, if $A \not\equiv 0 \pmod{p^2}$, then $D_n$ is divisible by exactly $p^3$ and the Alon--Tarsi conjecture
holds for $n$.
\end{corollary}

\begin{proof}
Let $k = m - 1$, which is even. Since $A_k(n,a) \in \Z[a]$, Lemma~\ref{lem:7.2}(2) gives
$A_k(n, p+1) \equiv A\,(1 + pn/m) \pmod{p^2}$, and $n/m$ is $p$-integral. By Corollary~\ref{cor:3.2},
$g_n(-k) \equiv 0 \pmod p$, so Lemma~\ref{lem:7.1} gives $p \mid A$ and then $A_k(n,p+1) \equiv A \pmod{p^2}$. Modulo
$p$ the factor in Lemma~\ref{lem:7.1} is $-1/(m^2 (m-1)!)$, by Wilson's theorem and since $n - 1$ is odd. With
$U_n = -g_n(1-n) \equiv -g_n(-k) \pmod{p^2}$ (Lemma~\ref{lem:2.4} and Proposition~\ref{prop:4.1}) this gives the first
congruence. Finally $n!/p \equiv -m!$ and $(n-1)!/p \equiv -(m-1)!$ modulo $p$, and $D_n = n!\,(n-1)!\,U_n$.
\end{proof}

For $m = 3$, the corollary and Theorem~\ref{thm:1.1} give $A_2(p+3,1)/p \equiv -108\,(4K_6(p) - 5) \pmod p$, a
congruence for a signed count of Latin rectangles with three rows.

\subsection{A pairing formula}\label{sec:7.2}

Let $k \ge 0$, $q = k + 2$, and let $\mathcal I = \{0, 1, \dots, k+1\}$ be the set of indices of the permutations
$\pi_0, \dots, \pi_{k+1}$ in $S_k(N)$. For every nonempty $B \subseteq \mathcal I$ take a variable $z_B$: if $|B|$ is even,
$z_B = y_B$ is an ordinary (commuting) variable; if $|B|$ is odd, $z_B = \theta_B$ is a Grassmann variable, so that
$\theta_B\theta_C = -\theta_C\theta_B$ and $\theta_B^2 = 0$, and the $y_B$ commute with everything. Fix a total order of
the nonempty subsets of $\mathcal I$. For a set partition $\tau$ of $\mathcal I$ let $z^\tau$ be the product of the
variables of its blocks in this order, let $\varepsilon(\tau)$ be the sign of the permutation of $\mathcal I$ obtained by
writing the blocks of $\tau$ in this order, each block in increasing order, and let
$\mu(\tau) = \prod_{B \in \tau} (-1)^{|B|-1} (|B|-1)!$ be the M\"obius function of the partition lattice (see \cite[p.~80]{GesselBAMS} for this product formula) from the
partition into singletons to $\tau$. Put
\[
  P = -\sum_{\tau:\ \{0\} \notin \tau} \mu(\tau)\, \varepsilon(\tau)\, z^\tau, \qquad
  Q = \sum_{\tau} \varepsilon(\tau)\, z^\tau ,
\]
the first sum over the partitions in which $0$ is not a singleton. If $q$ is even, every partition of $\mathcal I$ has
an even number of odd blocks, so all monomials of $P$ and $Q$ commute with each other; for odd $q$ this fails, and
$P^N$, $Q^N$ are the powers in the (noncommutative) algebra. In the application in Section~\ref{sec:7.3}, $k = 4$ and
$q = 6$ is even. The algebra is the tensor product of $\Z[y_B]$ with the
exterior algebra over $\Z$ on the $\theta_B$, so the normal monomials below form a $\Z$-basis. Every product of variables is
$0$ or $\pm$ a \emph{normal monomial} $y^\alpha\theta_{\mathcal J}$, where $\mathcal J$ is a set of odd blocks and
$\theta_{\mathcal J}$ is the product of its variables in increasing order. Define a bilinear pairing by
\[
  \langle y^\alpha\theta_{\mathcal J},\, y^\beta\theta_{\mathcal J'} \rangle
  = [\alpha = \beta]\,[\mathcal J = \mathcal J']\, \prod_B \alpha_B! .
\]
On the commuting variables this is the Fischer inner product $\langle f, g \rangle = f(\partial)\, g\,|_{y=0}$.

\begin{theorem}\label{thm:7.4}
For every $k \ge 0$ and $N \ge 0$, $S_k(N) = \langle P^N, Q^N \rangle$. For even $k$, hence,
$A_k(N,1) = \langle P^N, Q^N\rangle / N!$.
\end{theorem}

\begin{proof}
\emph{Step 1: rows.} For a tuple $\pi = (\pi_0, \dots, \pi_{k+1})$ and a vertex $v$, let $\tau_v(\pi)$ be the partition
of $\mathcal I$ into the classes of equal values $\pi_i(v)$. The condition on row $v$ in $S_k(N)$ is $f(\tau_v(\pi)) = 1$,
where $f(\tau) = 1$ if the indices $1, \dots, k+1$ lie in different blocks of $\tau$ and $0$ is not a singleton, and
$f(\tau) = 0$ otherwise. Write $\tau' \le \tau$ if $\tau'$ refines $\tau$, and $\hat 0$ for the partition into
singletons. If $1, \dots, k+1$ lie in different blocks, then either $0$ shares its block with exactly one of them or
$\tau = \hat 0$; so $f = h - \delta$ with $h(\tau) = [1, \dots, k+1 \text{ in different blocks}]$ and
$\delta(\tau) = [\tau = \hat 0]$. I claim that $f(\tau) = \sum_{\tau' \le \tau} g(\tau')$ with
\[
  g(\tau') = -\mu(\tau')\, [\{0\} \notin \tau'] .
\]
Indeed $\sum_{\tau' \le \tau} \mu(\tau') = \delta(\tau)$ by the definition of the M\"obius function, and the partitions
$\tau' \le \tau$ in which $\{0\}$ is a singleton correspond to the partitions of $\{1, \dots, k+1\}$ refining the
restriction of $\tau$, with the same value of $\mu$, so their sum is $h(\tau)$. Inserting this,
\[
  S_k(N) = \sum_{(\tau'_v)_{v \in [N]}} \prod_v g(\tau'_v) \sum_{\pi} \prod_i \sgn\pi_i ,
\]
where the inner sum runs over the tuples with $\pi_i(v) = \pi_j(v)$ whenever $i$ and $j$ lie in a common block of
$\tau'_v$, for all $v$.

\emph{Step 2: tokens.} Fix $(\tau'_v)$. Call a pair $(v, B)$ with $B \in \tau'_v$ a \emph{token} sent by $v$. A tuple
$\pi$ in the inner sum assigns to each token a column $c(v,B)$ (the common value $\pi_i(v)$, $i \in B$), and the condition
that every $\pi_i$ is a permutation says that the tokens received by each column $c$ form a partition $\sigma_c$ of
$\mathcal I$. Grouping by $(\sigma_c)_{c \in [N]}$, the tuple is given by a bijection $\beta_B$, for every block $B$,
from the $e_B$ tokens of type $B$ sent by the rows to the $e_B$ tokens of type $B$ received by the columns (the
numbers must agree). Conversely, partitions $(\sigma_c)$ with the same numbers $e_B$ and bijections $(\beta_B)$
determine a unique tuple $\pi$ compatible with $(\tau'_v)$. Hence
\[
  S_k(N) = \sum_{(\tau'_v),\,(\sigma_c)} \prod_v g(\tau'_v) \sum_{(\beta_B)} \prod_i \sgn\pi_i .
\]

\emph{Step 3: the sign.} Let $X = [N] \times \mathcal I$ and $\Theta(v,i) = (\pi_i(v), i)$. Then $\Theta$ is a
permutation of $X$ acting on $[N] \times \{i\}$ as $\pi_i$, so $\sgn\Theta = \prod_i \sgn\pi_i$. To compute it, order the
source $X$ by rows, and within row $v$ by the tokens of $v$ in the order of their blocks, each token by increasing $i$;
this differs from the lexicographic order of $X$ by the permutation with sign $\prod_v \varepsilon(\tau'_v)$. Order the
target $X$ in the same way by columns and received tokens; this costs $\prod_c \varepsilon(\sigma_c)$. With respect to
these two orders, $\Theta$ maps each token, as a consecutive segment, onto its image token, preserving the order inside
the segment. A permutation that moves consecutive segments of lengths $b_1, b_2, \dots$ as wholes has sign
$\prod (-1)^{b_j b_l}$ over the pairs of segments whose order is reversed, and only pairs of odd tokens contribute. Hence
\[
  \prod_i \sgn\pi_i = \prod_v \varepsilon(\tau'_v) \prod_c \varepsilon(\sigma_c)\; \kappa ,
\]
where $\kappa$ is the sign of the permutation that takes the odd tokens from their order on the row side to their order
on the column side.

\emph{Step 4: the bijections.} Changing $\beta_B$ by a transposition swaps the values of two rows in each $\pi_i$,
$i \in B$, and multiplies $\prod_i \sgn\pi_i$ by $(-1)^{|B|}$. For even $|B|$ all $e_B!$ bijections therefore give the same
sign. For odd $|B|$ and $e_B \ge 2$, the bijections come in pairs of opposite sign and cancel. Only terms with
$e_B \le 1$ for all odd $B$ remain, and each of them is counted $\prod_{|B| \text{ even}} e_B!$ times with the sign of
Step 3.

\emph{Step 5: the pairing.} Expanding $P^N$ as an ordered product of $N$ factors, one for each row, gives
$\sum_{(\tau'_v)} \prod_v g(\tau'_v)\varepsilon(\tau'_v) \cdot z^{\tau'_1} \cdots z^{\tau'_N}$, and the product of the
variables is $0$ if an odd variable repeats and otherwise $\kappa_R\, y^\alpha\theta_{\mathcal J}$, where $\alpha_B = e_B$
and $\kappa_R$ is the sign that sorts the odd variables from their row order. The same holds for $Q^N$ with the columns,
weights $\varepsilon(\sigma_c)$ and a sign $\kappa_C$. The pairing of the two normal monomials is
$[\text{equal}]\prod_B e_B!$, and $\kappa_R\kappa_C = \kappa$. Comparing with Steps 2 to 4 gives
$S_k(N) = \langle P^N, Q^N\rangle$, and Lemma~\ref{lem:7.2}(1) gives the second statement.
\end{proof}

The smallest case shows the mechanism. For $k = 0$ the condition says $\pi_0 = \pi_1$, so $S_0(N) = N!$. Here
$\mathcal I = \{0, 1\}$; write $y = y_{\{0,1\}}$, $\theta_0 = \theta_{\{0\}}$, $\theta_1 = \theta_{\{1\}}$ and order the
subsets as $\{0\}, \{1\}, \{0,1\}$. The only partition in which $0$ is not a singleton is $\{\{0,1\}\}$, with
$\mu = -1$, so $P = y$ and $Q = y + \theta_0\theta_1$. Since $(\theta_0\theta_1)^2 = 0$, one has
$Q^N = y^N + N y^{N-1}\theta_0\theta_1$, and $\langle P^N, Q^N\rangle = \langle y^N, y^N\rangle = N!$. In the language of
the proof, every row sends one token of type $\{0,1\}$, so every column must receive one, and the $N!$ bijections
between them are the $N!$ choices of $\pi_0 = \pi_1$. The term with $\theta_0\theta_1$ describes columns that receive two
separate tokens, which no row sends, and it pairs to zero. Figure~\ref{fig:tokens} shows Steps 1 to 4 for $k = 2$, where
the signs matter, and Table~\ref{tab:dict} summarises the translation between the count and the algebra.

\begin{table}[ht]
\centering
\small
\begin{tabular}{ll}
\hline
the count $S_k(N)$ & the pairing $\langle P^N, Q^N\rangle$ \\
\hline
row $v$ & one factor $P$ of $P^N$ \\
column $c$ & one factor $Q$ of $Q^N$ \\
a token of type $B$ (indices with equal values) & the variable $z_B$ \\
inclusion and exclusion over the condition on a row & the coefficients $-\mu(\tau)$ in $P$ \\
the $e_B!$ bijections between tokens of type $B$ & the factor $\alpha_B!$ in the pairing \\
two lines of odd type cross, the sign changes & $\theta_B\theta_C = -\theta_C\theta_B$ \\
two tokens of the same odd type cancel (Step~4) & $\theta_B^2 = 0$ \\
\hline
\end{tabular}
\caption{The translation in the proof of Theorem~\ref{thm:7.4}. Lines join the tokens sent by the rows to the tokens received by the columns, as in Figure~\ref{fig:tokens}.}
\label{tab:dict}
\end{table}

\begin{figure}[H]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  tok/.style={draw, rounded corners=2pt, inner sep=2pt, minimum height=13pt, minimum width=20pt},
  ev/.style={tok, fill=blue!12, thick},
  od/.style={tok, fill=orange!30, dashed, thick},
  grp/.style={draw, black!50, rounded corners=4pt, inner sep=3pt},
  le/.style={semithick},
  lo/.style={semithick, dashed}]
  \node[ev] (r1a) at (-0.45,0) {$\{0,1\}$};
  \node[ev] (r1b) at (0.45,0) {$\{2,3\}$};
  \node[od] (r2a) at (3.55,0) {$\{0,1,2\}$};
  \node[od] (r2b) at (4.45,0) {$\{3\}$};
  \node[ev] (r3a) at (7.1,0) {$\{0,1\}$};
  \node[od] (r3b) at (7.95,0) {$\{2\}$};
  \node[od] (r3c) at (8.7,0) {$\{3\}$};
  \node[grp, fit=(r1a)(r1b), label={above:row $v = 1$}] {};
  \node[grp, fit=(r2a)(r2b), label={above:row $v = 2$}] {};
  \node[grp, fit=(r3a)(r3c), label={above:row $v = 3$}] {};
  \node[ev] (c1a) at (-0.85,-2) {$\{0,1\}$};
  \node[od] (c1b) at (0,-2) {$\{3\}$};
  \node[od] (c1c) at (0.75,-2) {$\{2\}$};
  \node[ev] (c2a) at (3.55,-2) {$\{2,3\}$};
  \node[ev] (c2b) at (4.45,-2) {$\{0,1\}$};
  \node[od] (c3a) at (7.55,-2) {$\{0,1,2\}$};
  \node[od] (c3b) at (8.45,-2) {$\{3\}$};
  \node[grp, fit=(c1a)(c1c), label={below:column $c = 1$}] {};
  \node[grp, fit=(c2a)(c2b), label={below:column $c = 2$}] {};
  \node[grp, fit=(c3a)(c3b), label={below:column $c = 3$}] {};
  \draw[le] (r1a.south) -- (c1a.north);
  \draw[le] (r1b.south) -- (c2a.north);
  \draw[lo] (r2a.south) -- (c3a.north);
  \draw[lo] (r2b.south) -- (c1b.north);
  \draw[le] (r3a.south) -- (c2b.north);
  \draw[lo] (r3b.south) -- (c1c.north);
  \draw[lo] (r3c.south) -- (c3b.north);
  \node[ev, anchor=west] (le1) at (10.0,-0.55) {$B$};
  \node[anchor=west] at (le1.east) {even $|B|$, variable $y_B$};
  \node[od, anchor=west] (le2) at (10.0,-1.25) {$B$};
  \node[anchor=west] at (le2.east) {odd $|B|$, variable $\theta_B$};
  \node[anchor=west, align=left] at (9.95,0.2) {rows: factors of $P^N$};
  \node[anchor=west, align=left] at (9.95,-2.0) {columns: factors of $Q^N$};
  \node[anchor=west] at (-1.45,0.75) {(a)};
  \node[anchor=west] at (-1.45,-3.35) {(b)};
  \foreach \dx/\sw/\lab in {0.6/0/{as in (a): sign $\varepsilon$}, 5.6/1/{lines of type $\{3\}$ exchanged: sign $-\varepsilon$}} {
    \begin{scope}[xshift=\dx cm, yshift=-3.55cm]
      \node[od] (x2) at (0.6,0) {$\{3\}$}; \node[anchor=south, font=\tiny] at (x2.north) {row $2$};
      \node[od] (x3) at (2.4,0) {$\{3\}$}; \node[anchor=south, font=\tiny] at (x3.north) {row $3$};
      \node[od] (y1) at (0.6,-1.15) {$\{3\}$}; \node[anchor=north, font=\tiny] at (y1.south) {column $1$};
      \node[od] (y3) at (2.4,-1.15) {$\{3\}$}; \node[anchor=north, font=\tiny] at (y3.south) {column $3$};
      \ifnum\sw=0
        \draw[lo] (x2.south) -- (y1.north); \draw[lo] (x3.south) -- (y3.north);
      \else
        \draw[lo] (x2.south) -- (y3.north); \draw[lo] (x3.south) -- (y1.north);
      \fi
      \node[anchor=north] at (1.5,-1.75) {\lab};
    \end{scope}
  }
\end{tikzpicture}
\caption{Steps 1 to 4 of the proof of Theorem~\ref{thm:7.4} for $k = 2$, $\mathcal I = \{0, 1, 2, 3\}$ and $N = 3$. Row $v$ sends one token for each block of its partition $\tau'_v$, in which $0$ is not a singleton; column $c$ receives tokens that form a partition $\sigma_c$ of $\mathcal I$, and the lines are the bijections $\beta_B$ between tokens of the same type $B$. (a) The odd type $\{3\}$ occurs twice. (b) Exchanging the two lines of type $\{3\}$ swaps the values of rows $2$ and $3$ in $\pi_3$ and changes the sign of the term, so the two terms cancel (Step 4).}
\label{fig:tokens}
\end{figure}

For unsigned counts of Latin rectangles, Steps 1, 2 and 5 have a precursor: Gessel \cite{GesselBAMS} weights the colour
classes of the edges between two vertices by M\"obius functions of partition lattices, cuts the edges into half-edge
blocks and pairs blocks of the same type, which gives a formula for the number of $k \times n$ Latin rectangles and
shows that it is P-recursive in $n$ for fixed $k$. Expressions of such counts by symmetric functions in several sets of
variables go back to MacMahon \cite[Section~10]{Gessel90}; Gessel \cite[Sections~8--11]{Gessel87} develops them. The new features of
Theorem~\ref{thm:7.4} are the signs (Steps 3 and 4), which the Grassmann variables carry, and the extra permutation $\pi_0$; for six
indices, Theorem~\ref{thm:closed} below gives the corresponding P-recursiveness for the signed count.

The theorem turns a signed count of Latin rectangles with an extra permutation into an algebraic expression in a fixed
number of variables, $2^{k+2} - 1$, which depends on $k$ but not on $N$; the work needed to evaluate
$\langle P^N, Q^N\rangle$ still grows with $N$. Its first consequence is a congruence modulo $p$ of Lucas type.

\begin{theorem}\label{thm:7.5}
Let $m \ge 1$ be odd, $k = m - 1$, $p$ a prime and $0 \le a < p$. Then
\[
  A_k(p+a, 1) \equiv m!\, A_k(a, 1) \pmod p .
\]
In particular $p \mid A_k(p+m, 1)$ if $3 \le m < p$, since then $A_k(m,1) = 0$.
\end{theorem}

\begin{proof}
All coefficients of $P$ and $Q$ are integers, and the monomials of $P$ commute, so in the ring of integral combinations
of normal monomials $P^p = \sum_M c_M^p M^p + p\Delta$ with $P = \sum_M c_M M$ and integral $\Delta$. A monomial with an odd
variable has $M^p = 0$, and $c_M^p \equiv c_M \pmod p$. The same holds for $Q$. Let $N = p + a$. In a normal monomial
$M = y^\alpha\theta_{\mathcal J}$ of $P^N$ every $\alpha_B \le N < 2p$, so $\prod_B \alpha_B!$ is divisible by $p$ exactly
$h(M)$ times, where $h(M)$ is the number of $B$ with $\alpha_B \ge p$. In $P^N = P^a P^p$, the part $P^a\sum c_M M^p$ only
has monomials with $h \ge 1$. Hence monomials with $h(M) = 0$ have coefficients divisible by $p$ in $P^N$ and in $Q^N$
and contribute $0$ modulo $p^2$ to $\langle P^N, Q^N\rangle$, and monomials with $h(M) \ge 2$ contribute $0$ modulo $p^2$
as well. If $h(M) = 1$, then modulo $p$ the coefficient of $M$ comes from a term $c_{M'}M'^p$, where $M' = z^\tau$ for a
partition $\tau$ of $\mathcal I$; since $M'^p$ has exponent at least $p$ at every block of $\tau$, the partition $\tau$
has a single block, so $M' = y_{\mathcal I}$, whose coefficient is $-\mu(\{\mathcal I\}) = (q-1)! = m!$ in $P$ and $1$ in $Q$. Writing
$M = y_{\mathcal I}^p M_0$, where $M_0$ is a monomial of $P^a$ with $y_{\mathcal I}$-exponent $b \le a$, the factor
$\prod \alpha_B!$ of $M$ is that of $M_0$ times $(p+b)!/b! = (b+1)\cdots(b+p) \equiv -p \pmod{p^2}$ (the factor $p$
occurs once, since $b < p$, and the other $p - 1$ factors run through the nonzero residues modulo $p$, whose product
is $-1$ by Wilson's theorem). Altogether
$\langle P^N, Q^N\rangle \equiv -p\, m!\, \langle P^a, Q^a\rangle \pmod{p^2}$, and $N! \equiv -p\, a! \pmod{p^2}$. Dividing,
Theorem~\ref{thm:7.4} gives the congruence. For $N = m$, the identity and $k$ arc-disjoint derangements fill the all-ones
matrix $J$ of order $m$, so every determinant in $A_k(m,1)$ is $\det J = 0$.
\end{proof}

For unsigned counts, Stones and Wanless \cite{SW10} prove congruences of the same shape for the numbers $R_{k,n}$ of
reduced $k \times n$ Latin rectangles, by letting a cyclic group act on blocks of columns; among them
$R_{k,n+p} \equiv (-1)^{k-1}(k-1)!\, R_{k,n} \pmod p$ for primes $p \ge k$. Theorem~\ref{thm:7.5} is a signed analogue
for the counts $A_k$, which carry the extra permutation $\pi_0$ and the determinant.

Together with Lemma~\ref{lem:7.1} and $g_n(1-n) \equiv g_n(1-m) \pmod p$, this gives once more the divisibility
$p \mid U_{p+m}$ for odd $m$ with $3 \le m < p$, without Corollary~\ref{cor:3.2}.

\subsection{Five layers}\label{sec:7.3}

For $k = 4$ there are six indices, and the blocks are the $15$ pairs, the $15$ sets of size $4$ and the whole set
$\mathcal I$ (even), and the $6$ singletons, the $20$ sets of size $3$ and the $6$ sets of size $5$ (odd). The
partitions of $\mathcal I$ into even blocks have the types $2+2+2$, $4+2$ and $6$, with coefficients $1$, $-6$ and
$120$ in $P$ (times $\varepsilon$) and $1$ in $Q$. For the type $2+2+2$, $\sum_\tau \varepsilon(\tau) z^\tau$ is the
Pfaffian $\operatorname{pf}(Y)$ of the antisymmetric $6 \times 6$ matrix $Y$ with entries $Y_{ij} = y_{\{i,j\}}$ for
$i < j$: the shuffle sign of a perfect matching is the sign of the word $i_1j_1i_2j_2i_3j_3$ with $i_r < j_r$, which does not
depend on the order of the pairs, and this is the sign in the usual definition of the Pfaffian.

\begin{lemma}\label{lem:7.6}
For $k = 4$, as formal power series in $s$ and $t$ with $u = st$,
\[
  \langle e^{sP}, e^{tQ}\rangle = e^{120u}\, \mathbb E\Bigl[e^{-6u|Y|^2} e^{s\operatorname{pf}(Y) +
  t\operatorname{pf}(\overline Y)} \prod_i (1 + S_i)\Bigr],
\]
where $|Y|^2 = \sum_e |Y_e|^2$ over the $15$ pair variables, the expectation acts on the pair variables as the expectation for independent
standard complex Gaussians $Y_e$ and on the Grassmann variables by the pairing of Section~\ref{sec:7.2}, and the $S_i$ are finitely many explicit terms that
contain Grassmann variables (listed in Appendix~\ref{sec:B}). Moreover, for polynomials $f$, $g$ in the pair variables that are homogeneous of the same
degree $D$,
\[
  \mathbb E\bigl[e^{-c|Y|^2} f(Y)\, g(\overline Y)\bigr] = (1+c)^{-15-D}\,\langle f, g\rangle .
\]
\end{lemma}

\begin{proof}
For polynomials in commuting variables, $\langle f, g\rangle = \mathbb E\,[f(Y)\,g(\overline Y)]$ for independent standard
complex Gaussians, since $\mathbb E\,Y^a\overline Y^b = [a=b]\,a!$; all identities hold coefficientwise in $s$ and $t$,
where they are finite. If a commuting variable $y$ occurs only linearly, as $s\alpha y$ in the exponent on one side and
$t\beta y$ on the other, with even $\alpha$, $\beta$ free of $y$, then $\mathbb E\,e^{\lambda Y + \nu\overline Y} =
e^{\lambda\nu}$ gives the factor $e^{st\alpha\beta}$. The variable $y_{\mathcal I}$ occurs only in the terms
$120\,y_{\mathcal I}$ of $P$ and $y_{\mathcal I}$ of $Q$, which gives $e^{120u}$. A set $B$ of size $4$ occurs only
together with its complementary pair $\{i,j\}$, in the types $4+2$ and $4+1+1$; its contraction gives the scalar factor
$e^{-6u|y_{ij}|^2}$ times a factor whose exponent contains Grassmann variables. The terms of type $2+2+2$ add up to
$\operatorname{pf}(Y)$. All remaining terms of $P$ and $Q$, and the Grassmann parts of the contractions, contain Grassmann
variables; they are even and square to zero, so their exponentials are $1 + S_i$. Finally
$\mathbb E[e^{-c|Y|^2}Y^a\overline Y^b] = [a=b]\,a!\,(1+c)^{-|a|-15}$ for the $15$ pair variables.
\end{proof}

For the part without Grassmann variables, Lemma~\ref{lem:7.6} and the antisymmetric Cayley identity
$\operatorname{pf}(\partial)\operatorname{pf}(Y)^s = s(s+2)(s+4)\operatorname{pf}(Y)^{s-1}$ \cite[Theorem~2.3]{CSS} already
give a closed formula. The Grassmann variables and the pair variables with insertions remain. To evaluate the pairing I
first compute the moments of the Pfaffian exactly, using only elementary identities and one classical fact about
representations of $\mathrm{GL}_6$.

Representation theory enters through a symmetry. The $15$ pair variables are the entries of the antisymmetric
matrix $Y$, and $\mathrm{GL}_6$ acts on $Y$ by $Y \mapsto gYg^T$, which multiplies $\operatorname{pf}(Y)$ by $\det g$.
Because of this symmetry, the pairing of powers of the Pfaffian with other polynomials need not be computed monomial
by monomial: it suffices to know it on one polynomial $f_\lambda$ for each partition $\lambda$ with at most three parts
(Proposition~\ref{prop:pfmom}). Section~\ref{sec:7.5} then reduces the resulting series to the Euler series of
factorials. Theorem~\ref{thm:crit5} and the orders $94$ and $118$ use only the statement of
Theorem~\ref{thm:closed}.

\subsection{Pfaffian moments}\label{sec:7.4}

Write $\partial_e = \partial/\partial y_e$ for the $15$ pair variables and $\operatorname{pf}(\partial)$ for the
Pfaffian of the antisymmetric matrix of these derivatives. Let $\operatorname{pf}_2 = y_{01}$,
$\operatorname{pf}_4 = y_{01}y_{23} - y_{02}y_{13} + y_{03}y_{12}$ and $\operatorname{pf}_6 = \operatorname{pf}(Y)$ be the
leading principal sub-Pfaffians, and for a partition $\lambda = (\lambda_1 \ge \lambda_2 \ge \lambda_3 \ge 0)$ put
\[
  f_\lambda = \operatorname{pf}_2^{\lambda_1-\lambda_2} \operatorname{pf}_4^{\lambda_2-\lambda_3}
  \operatorname{pf}_6^{\lambda_3}, \qquad
  \kappa_\lambda(K) = \prod_{i=1}^{3} \frac{(\lambda_i + K + s_i)!}{(\lambda_i + s_i)!}, \quad s = (4, 2, 0) .
\]
Let $V_D$ be the space of homogeneous polynomials of degree $D$ in the pair variables. For $g \in \mathrm{GL}_6(\mathbb C)$
write $c_g(Y) = g Y g^T$.

\begin{lemma}\label{lem:pfaux}
\begin{enumerate}
\item $\langle y_e f, h\rangle = \langle f, \partial_e h\rangle$; hence $\langle \operatorname{pf}\cdot f, h\rangle =
\langle f, \operatorname{pf}(\partial) h\rangle$.
\item For every polynomial $\varphi$ and $g \in \mathrm{GL}_6$,
$\operatorname{pf}(\partial)(\varphi \circ c_g) = \det(g)\,(\operatorname{pf}(\partial)\varphi) \circ c_g$.
\item For $K \ge 0$ the operator $\Delta_K = \operatorname{pf}(\partial)^K \circ \operatorname{pf}^K$ maps $V_D$ to $V_D$
and commutes with the action of the Lie algebra $\mathfrak{gl}_6$ by the derivations
$X_A\varphi(Y) = \frac{d}{d\epsilon}\varphi((1+\epsilon A)Y(1+\epsilon A)^T)|_{\epsilon=0}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On monomials both sides are $[\alpha + e = \beta]\,\beta!$. (2) With $\langle Z, Y\rangle = \sum_{i<j} z_{ij}y_{ij}$ one
has $\langle Z, gYg^T\rangle = \langle g^T Z g, Y\rangle$ and $\operatorname{pf}(\partial) e^{\langle Z, Y\rangle} =
\operatorname{pf}(Z) e^{\langle Z, Y\rangle}$, so $\operatorname{pf}(\partial) e^{\langle Z, gYg^T\rangle} =
\operatorname{pf}(g^T Z g) e^{\langle g^TZg, Y\rangle} = \det(g) \operatorname{pf}(Z) e^{\langle Z, gYg^T\rangle}$;
comparing coefficients of the monomials in $Z$ gives the claim. (3) Since $\operatorname{pf}(gYg^T) = \det(g)
\operatorname{pf}(Y)$, $[X_A, \operatorname{pf}^K] = K \operatorname{tr}(A) \operatorname{pf}^K$, and differentiating (2) at
$g = 1 + \epsilon A$ gives $[X_A, \operatorname{pf}(\partial)] = -\operatorname{tr}(A)\operatorname{pf}(\partial)$. Hence
$[X_A, \Delta_K] = \operatorname{pf}(\partial)^K[X_A, \operatorname{pf}^K] + [X_A, \operatorname{pf}(\partial)^K]
\operatorname{pf}^K = 0$.
\end{proof}

\begin{lemma}\label{lem:relinv}
Let $B$ be the group of lower triangular matrices in $\mathrm{GL}_6(\mathbb C)$ and $Y_0 = \operatorname{diag}(J,J,J)$
with $J = \left(\begin{smallmatrix} 0 & 1 \\ -1 & 0 \end{smallmatrix}\right)$.
\begin{enumerate}
\item For $g \in B$, $\operatorname{pf}_{2r}(c_g(Y)) = g_{00}g_{11}\cdots g_{2r-1,2r-1}\operatorname{pf}_{2r}(Y)$.
\item Every $Y$ with $\operatorname{pf}_2\operatorname{pf}_4\operatorname{pf}_6(Y) \ne 0$ is $c_g(Y_0)$ for some $g \in B$.
\item If a polynomial $\varphi$ satisfies $\varphi(c_g(Y)) = \chi(g)\varphi(Y)$ for all $g \in B$, where $\chi$ is the
character $(g_{00}g_{11})^{a+b+c}(g_{22}g_{33})^{b+c}(g_{44}g_{55})^{c}$ of $T = \operatorname{pf}_2^a\operatorname{pf}_4^b
\operatorname{pf}_6^c$, then $\varphi = \varphi(Y_0)\,T$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The leading $2r \times 2r$ block of $gYg^T$ is $g'Y'g'^T$ with the leading blocks $g'$, $Y'$. (2) By induction: if
$y_{01} \ne 0$, then $Y = L \operatorname{diag}(y_{01}J, S) L^T$ with a lower unitriangular $L$ and the antisymmetric
Schur complement $S$, whose leading sub-Pfaffians are $\operatorname{pf}_{2r}(Y)/y_{01} \ne 0$ by (1); and
$y_{01}J = c_d(J)$ with $d = \operatorname{diag}(y_{01}, 1)$. (3) $T$ has the same character and $T(Y_0) = 1$, so $\varphi
= \varphi(Y_0)T$ on the dense set of (2), hence everywhere.
\end{proof}

\begin{lemma}\label{lem:bfunc}
For integers $a, b \ge 0$ and $c \ge 1$,
\[
  \operatorname{pf}(\partial)\bigl(\operatorname{pf}_2^a\operatorname{pf}_4^b\operatorname{pf}_6^c\bigr)
  = c\,(b+c+2)\,(a+b+c+4)\; \operatorname{pf}_2^a\operatorname{pf}_4^b\operatorname{pf}_6^{c-1} .
\]
Consequently $\Delta_K f_\lambda = \kappa_\lambda(K) f_\lambda$ for every partition $\lambda$ with at most three parts.
\end{lemma}

\begin{proof}
Let $F = \operatorname{pf}_2^a\operatorname{pf}_4^b\operatorname{pf}_6^c$, $A = a+b+c$, $B' = b+c$. By Lemma~\ref{lem:relinv}(1)
and Lemma~\ref{lem:pfaux}(2), $\operatorname{pf}(\partial)F$ satisfies the hypothesis of Lemma~\ref{lem:relinv}(3) for
$T = \operatorname{pf}_2^a\operatorname{pf}_4^b\operatorname{pf}_6^{c-1}$, so $\operatorname{pf}(\partial)F = e\,T$, where $e$ is
the coefficient of $m^* = y_{01}^{A-1}y_{23}^{B'-1}y_{45}^{c-1}$ in $\operatorname{pf}(\partial)F$. Call $01, 23, 45$ the
diagonal pairs. Every term of $\operatorname{pf}_2$, $\operatorname{pf}_4$, $\operatorname{pf}_6$ contains $0$, $2$ or $3$
non-diagonal variables, never exactly one. The coefficient of $m^*$ in $\operatorname{pf}(\partial)F$ is the sum over the
$15$ perfect matchings $\mu$ of $\sgn\mu$ times the coefficient of $m^* y_\mu$ in $F$ times the product of the
exponents of the three variables of $\mu$ in $m^*y_\mu$. The diagonal matching gives $AB'c$. The four matchings with the
diagonal pair $01$ or $23$ and two non-diagonal pairs meeting $\{4,5\}$ take these from one of the $c$ factors
$\operatorname{pf}_6$ and give $cA$ (twice) and $cB'$ (twice). The two matchings with $45$ take the non-diagonal pair from one
of the $b$ factors $\operatorname{pf}_4$ or one of the $c$ factors $\operatorname{pf}_6$, with the same sign, and give $cB'$
each. The eight matchings without diagonal pairs come from a single term of one factor $\operatorname{pf}_6$ and give $c$
each. Hence $e = AB'c + 2cA + 4cB' + 8c = c(A+4)(B'+2)$. Iterating with $c = \lambda_3 + K, \dots, \lambda_3 + 1$ gives
$\kappa_\lambda(K)$.
\end{proof}

For $\lambda = 0$ this is the antisymmetric Cayley identity \cite[Theorem~2.3]{CSS}. Identities of this kind
are known in greater generality: Caracciolo, Sokal and Sportiello \cite[Section~2.6]{CSS} point to generalisations of
the Cayley identity in which both the determinant and the differential operator are replaced by products of leading
principal minors. Lemma~\ref{lem:bfunc} is a case of the eigenvalue formula of Kostant and Sahi \cite[(4.4)]{KS91} for
the operators $\varphi^m \partial(\varphi)^m$ on symmetric tube domains: for the cone of positive definite
quaternionic Hermitian $3 \times 3$ matrices the complexification is the space of $6 \times 6$ antisymmetric
matrices, the principal minors are the leading sub-Pfaffians and the root multiplicity is $d = 4$
\cite[Section~5, type D]{KS91}, and the shifts $s_i = 2(3-i)$ in $\kappa_\lambda$ come from $d/2 = 2$. Rubenthaler and
Schiffmann \cite[Lemme~5.6, Th\'eor\`eme~5.7]{RS87} compute the $b$-functions of the fundamental relative invariants
of these prehomogeneous spaces in general. I include the short algebraic proof of the case needed here. The extension
from the vectors $f_\lambda$ to all polynomials uses one classical fact, the multiplicity-free decomposition of the
polynomials on antisymmetric matrices under $\mathrm{GL}_6$: each irreducible representation occurs at most once, and
those that occur in degree $D$ correspond to the partitions of $D$ into at most three parts (Schmid
\cite[p.~63, assertion~c)]{Schmid69} for all Hermitian symmetric spaces; for antisymmetric matrices Howe
\cite[Proposition~2]{Howe89} and Howe and Umeda \cite[(11.3.2)]{HU91}, who also give the Pfaffian highest weight vectors
\cite[(11.3.3)]{HU91}; Kostant and Sahi \cite[Theorem~0]{KS91} state it with the products of principal minors as
extremal weight vectors). I sketch the part of the argument that is used.

\begin{lemma}\label{lem:decomp}
$V_D = \sum_\lambda U(\mathfrak{gl}_6) f_\lambda$, the sum over the partitions $\lambda$ of $D$ into at most three parts.
\end{lemma}

\begin{proof}
$\mathrm{GL}_6$ acts on $V_D$ by $(\rho(g)\varphi)(Y) = \varphi(g^TYg)$, a polynomial representation. By complete
reducibility and the theorem of the highest weight, $V_D$ is spanned by the $U(\mathfrak{gl}_6)$-modules generated by
vectors $v$ that are eigenvectors of the upper triangular Borel subgroup with dominant polynomial weights. Such a $v \ne 0$
satisfies $v(Y_0) \ne 0$, since otherwise it vanishes on the dense set of Lemma~\ref{lem:relinv}(2), so its character is
trivial on the stabiliser of $Y_0$ in the diagonal torus and $v$ satisfies the hypothesis of Lemma~\ref{lem:relinv}(3); dominance gives $\alpha \ge \beta \ge \gamma \ge 0$ for its exponents, and $v$ is a multiple of
$f_{(\alpha,\beta,\gamma)}$. So $U(\mathfrak{gl}_6) f_\lambda$ is the irreducible representation with highest weight
$(\lambda_1,\lambda_1,\lambda_2,\lambda_2,\lambda_3,\lambda_3)$, and since its highest weight vectors form the line
spanned by $f_\lambda$, it occurs in $V_D$ exactly once.
\end{proof}

\begin{proposition}\label{prop:pfmom}
Let $f, h \in V_D$ and $h = \sum_\lambda h_\lambda$ with $h_\lambda \in U(\mathfrak{gl}_6) f_\lambda$. Then for every
$K \ge 0$, $\langle \operatorname{pf}^K f, \operatorname{pf}^K h\rangle = \sum_\lambda \kappa_\lambda(K) \langle f,
h_\lambda\rangle$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:pfaux}(1) the left side is $\langle f, \Delta_K h\rangle$; by Lemma~\ref{lem:pfaux}(3) and
Lemma~\ref{lem:bfunc}, $\Delta_K$ acts on $U(\mathfrak{gl}_6) f_\lambda$ by $\kappa_\lambda(K)$.
\end{proof}

\subsection{The closed form for five layers}\label{sec:7.5}

Start from Lemma~\ref{lem:7.6}. Every Grassmann variable occurs at most once in a nonzero monomial. Expanding the product and pairing the Grassmann
variables gives a finite sum $C = \sum c\, s^a t^b\, y^\gamma \otimes \overline{y}^{\gamma'}$ of monomials in the pair
variables on the two sides; for six indices it has $1\,651\,018$ terms, which I computed in exact integer arithmetic. Group them
by $G = (a, b, d, d')$ with $d = |\gamma|$, $d' = |\gamma'|$, put $\delta = |d - d'|/3$, $D = \max(d, d')$, and (for
$d \ge d'$; otherwise exchange the sides) $h = \operatorname{pf}^\delta y^{\gamma'} \in V_D$. With a decomposition
$h = \sum_\lambda h_\lambda$ as in Lemma~\ref{lem:decomp} put
\[
  W_{G,\lambda} = \sum_{\text{terms of } G} c\, \langle y^\gamma, h_\lambda\rangle .
\]
By Proposition~\ref{prop:pfmom} the moments $m_j = \sum c\,\langle y^\gamma, \Delta_1^j h\rangle$ equal $\sum_\lambda
W_{G,\lambda}\kappa_\lambda(1)^j$. For each fixed degree $D \le 7$ the numbers $\kappa_\lambda(1) = (\lambda_1+5)(\lambda_2+3)(\lambda_3+1)$ are
pairwise distinct for the partitions $\lambda$ of $D$ into at most three parts (across different degrees they can
coincide, for instance for $(1,1,0)$ and $(3,0,0)$). Every group $G$ has a single degree $D$, and $D \le 7$ for all
groups, so the $W_{G,\lambda}$ are determined by finitely many moments; they do not depend on the decomposition. I computed them exactly: there are $361$
nonzero weights, all integers. With the identity for the mass term in Lemma~\ref{lem:7.6} and Proposition~\ref{prop:pfmom} one obtains the coefficient formula
\begin{multline}\label{eq:7.coef}
  H(u) := e^{-120u}\sum_N A_4(N,1)\frac{u^N}{N!} \\
  = \sum_{G,\lambda} W_{G,\lambda}\, u^{\max(a,b)}(1+6u)^{-15-D}
  \sum_{j\ge0} \frac{\kappa_\lambda(j)}{j!\,(j+\delta)!}\, x^j,\qquad x = \frac{u}{(1+6u)^3} .
\end{multline}

The inner series are hypergeometric. For $\alpha \in \mathbb Z_{\ge 0}^3$ and $\delta \in \mathbb Z$ put
\[
  \Phi_{\alpha,\delta}(x) = \sum_{N\ge0} \frac{(N+\alpha_1)!\,(N+\alpha_2)!\,(N+\alpha_3)!}{N!\,(N+\delta)!}\,x^N
\]
(with $1/(N+\delta)! = 0$ for $N + \delta < 0$) and $\theta = x\,d/dx$.

\begin{lemma}\label{lem:contig}
As formal power series, $(\theta + \alpha_i + 1)\Phi_{\alpha,\delta} = \Phi_{\alpha+e_i,\delta}$ and
$(\theta + \delta)\Phi_{\alpha,\delta} = \Phi_{\alpha,\delta-1}$. The series $\Phi_0 = \Phi_{(0,2,4),2} = \sum_N (N+4)!\,x^N$
satisfies $\theta\Phi_0 = (x^{-1} - 5)\Phi_0 - 24x^{-1}$. Consequently, for $\alpha \ge (0,2,4)$ componentwise and
$\delta \le 2$, $\Phi_{\alpha,\delta} = r\Phi_0 + s$ with Laurent polynomials $r, s \in \mathbb Q[x, x^{-1}]$.
\end{lemma}

\begin{proof}
The first two identities hold coefficientwise, since $(N+\alpha_i+1)(N+\alpha_i)! = (N+\alpha_i+1)!$ and
$(N+\delta)/(N+\delta)! = 1/(N+\delta-1)!$ (both sides $0$ if $N + \delta \le 0$). The coefficient of $x^N$ in
$x(\theta+5)\Phi_0$ is $(N+4)!$ for $N \ge 1$ and $0$ for $N = 0$, so $\Phi_0 - x(\theta+5)\Phi_0 = 24$. Starting from
$\Phi_0$, apply the first two identities and replace $\theta\Phi_0$ after each step:
$(\theta + c)(r\Phi_0 + s) = (\theta r + cr - 5r + r/x)\Phi_0 + (\theta s + cs - 24r/x)$.
\end{proof}

\begin{theorem}[computer-assisted]\label{thm:closed}
There are integer polynomials $N_A$, $N_B$ of degree $31$ (listed in the code repository of Section~\ref{sec:comp}; $N_A = 5u^6 - 95u^7 +
\dots$, $N_B = -120u^6 + 1680u^7 - \dots$) such that
\[
  H(u) = \frac{N_A(u)\,\Phi_0(x) + N_B(u)}{48\,u^{10}(1+6u)^{15}}, \qquad x = \frac{u}{(1+6u)^3} .
\]
$H$ satisfies a linear differential equation $p_1H' + p_0H = q$ with integer polynomials $p_1, p_0, q$ of degrees $34$,
$35$, $35$, $u^2 \mid p_1$ and $p_0(0) = -1$. Consequently the coefficients $H_k$ of $H$ satisfy an integer recurrence
expressing $H_k$ through $H_0, \dots, H_{k-1}$; all $H_k$ are integers, and $H_k = (-120)^k/k!$ for $k \le 5$.
\end{theorem}

\begin{proof}
In \eqref{eq:7.coef}, $\kappa_\lambda(j)/(j!(j+\delta)!)$ is the coefficient of $x^j$ in
$\Phi_{\alpha,\delta}/\prod_i(\lambda_i+s_i)!$ with $\alpha = (\lambda_3, \lambda_2+2, \lambda_1+4) \ge (0,2,4)$, and
$\delta \le 2$. Lemma~\ref{lem:contig} turns every term into $r\Phi_0 + s$; summing the $361$ terms in exact rational
arithmetic gives $N_A$ and $N_B$. For $G(u) = \Phi_0(x(u))$ one has $x'/x = (1-12u)/(u(1+6u))$, so Lemma~\ref{lem:contig} gives
$u^2(1+6u)G' = (1-12u)\bigl[((1+6u)^3 - 5u)G - 24(1+6u)^3\bigr]$. Eliminating $G$ from this and the closed form (exact
polynomial arithmetic, then division by the greatest common divisor) gives the differential equation. Comparing
coefficients of $u^k$, the term $-H_k$ comes from $p_0(0) = -1$, and $u^2 \mid p_1$ means that $p_1H'$ involves only
$H_0, \dots, H_{k-1}$. Finally $A_4(0,1) = 1$ and $A_4(N,1) = 0$ for $1 \le N \le 5$ (for $N \le 4$ there are no four
arc-disjoint derangements, and for $N = 5$ every determinant is $\det J = 0$), so $H = e^{-120u} + O(u^6)$.
\end{proof}

The only non-rational ingredient of $H$ is the Euler series $\Phi_0$ of factorials. This explains why the second digit
for $n = p+5$ is again a sum of Kurepa type.

\begin{theorem}\label{thm:crit5}
For a prime $p \ge 7$ put, modulo $p$,
\[
  S_5(p) = -\frac{120^6}{5} + \sum_{i=6}^{p+5} (-1)^{i-6}(i-6)!\,120^{7-i} H_i .
\]
Then $A_4(p+5,1) \equiv p\,S_5(p) \pmod{p^2}$ and $D_{p+5}/p^3 \equiv \tfrac{24}{5} S_5(p) \pmod p$. In particular, if
$S_5(p) \not\equiv 0 \pmod p$, then $D_{p+5}$ is divisible by exactly $p^3$ and the Alon--Tarsi conjecture holds for
$n = p + 5$.
\end{theorem}

\begin{proof}
Let $N = p + 5$. Then $A_4(N,1) = \sum_{i=0}^N (N)_i 120^{N-i}H_i$ with integers $H_i$. For $i \ge 6$ the falling factorial
$(N)_i$ contains $p$ exactly once and $(N)_i/p \equiv 5!\,(-1)^{i-6}(i-6)!$, while $120^{N-i} \equiv 120^{6-i} \pmod p$.
For $i \le 5$, $H_i = (-120)^i/i!$ and the sum is $120^N\sum_{i\le5}(-1)^i\binom Ni = -120^N\binom{N-1}{5}
= -120^N p(p+1)(p+2)(p+3)(p+4)/120 \equiv -p\,120^6/5 \pmod{p^2}$. Corollary~\ref{cor:7.3} with $m = 5$ gives the rest.
\end{proof}

\begin{theorem}[computer-assisted]\label{thm:orders94}
$S_5(89) \equiv 41 \pmod{89}$ and $S_5(113) \equiv 20 \pmod{113}$. Hence $A_4(94,1) \equiv 89\cdot 41 \pmod{89^2}$,
$A_4(118,1) \equiv 113\cdot 20 \pmod{113^2}$, $D_{94}/89^3 \equiv 1 \pmod{89}$ and $D_{118}/113^3 \equiv 96 \pmod{113}$, and
the Alon--Tarsi conjecture holds for $n = 94$ and $n = 118$.
\end{theorem}

\begin{proof}
The values $H_k$ for $k \le 118$ follow from the recurrence of Theorem~\ref{thm:closed}; then Theorem~\ref{thm:crit5} gives
$\tfrac{24}{5}\cdot 41 \equiv 1 \pmod{89}$ and $\tfrac{24}{5}\cdot 20 \equiv 96 \pmod{113}$. This also proves
Theorem~\ref{thm:94}.
\end{proof}

\section{Computations}\label{sec:comp}

\paragraph{The order $26$.}
For $p = 23$ the partial sums of $j!\,6^{-j}$ modulo $23$ give $K_6(23) \equiv 5$, so $4K_6(23) - 5 \equiv 15$ and
Theorem~\ref{thm:1.1} gives $U_{26}/23 \equiv -6 \cdot 15 \equiv 2 \pmod{23}$. Since $26!/23 \equiv -6$ and
$25!/23 \equiv -2$ modulo $23$ by Wilson's theorem, $D_{26}/23^3 \equiv 12 \cdot 2 \equiv 1 \pmod{23}$. This proves
Corollary~\ref{cor:1.2}. As a
check of the reduction in Theorem~\ref{thm:6.1}, I also evaluated the generating function of Theorem~\ref{thm:5.5}
exactly for $n = 26$ in rational arithmetic; it gives $g_{26}(-2) \equiv 483 = 23 \cdot 21 \pmod{23^2}$, and indeed
$6(4\cdot 5 - 5) = 90 \equiv 21 \pmod{23}$. The independent checks of Theorem~\ref{thm:5.5} are described in
Appendix~\ref{sec:B}.

\paragraph{The orders $p + 3$ and $p + 2$.}
I computed $K_6(p)$ and $K_2(p)$ for all primes $p < 10^6$ (each in $O(p)$ operations). The congruence
$4K_6(p) \equiv 5$ holds only for $p = 59729$, and $K_2(p) \equiv 1$ only for $p = 234781$; the latter agrees with
Berndsen's search below $2^{20}$ \cite{Berndsen}. Heuristically, if the
residues behaved like random elements of $\F_p$, one would expect about $\sum_p 1/p$ exceptions below $x$, which grows
like $\log\log x$; the two single exceptions are consistent with this. The theorem of Glynn covers $n = p-1$ and the
theorem of Drisko covers $n = p+1$, and Theorem~\ref{thm:1.1} covers $n = p+3$ unless $p = 59729$.

\paragraph{The orders $p + 5$.}
Theorem~\ref{thm:closed} rests on exact computations: the elimination of the Grassmann variables ($1\,651\,018$ terms, exact
integers), the $361$ weights $W_{G,\lambda}$ (exact solution of the Vandermonde systems), the reduction of the occurring
hypergeometric series to $\Phi_0$ by Lemma~\ref{lem:contig}, the polynomials $N_A$, $N_B$, and the elimination giving the
differential equation (exact polynomial arithmetic). The programs that carry out the whole chain, starting from the
definition of $P$ and $Q$ in Theorem~\ref{thm:7.4} (export of the summands of the pairing, elimination of the Grassmann
variables, moments, Vandermonde systems, weights, $N_A$, $N_B$ and the differential equation), are available at
\url{https://github.com/totallyunknown/alon-tarsi-orders-code} (tag \texttt{alon-tarsi-26-v1}); the elimination takes about two minutes and 6\,GB of memory. In addition there is a
short stand-alone program that reads only the $361$ weights and the polynomials and checks the closed form, the
differential equation and the recurrence, and recomputes the residues for $n = 94$ and $n = 118$ and
Table~\ref{tab:8.1}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{rrr@{\qquad}rrr@{\qquad}rrr}
\hline
$p$ & $A/p$ & $D/p^3$ & $p$ & $A/p$ & $D/p^3$ & $p$ & $A/p$ & $D/p^3$ \\
\hline
7 & 3 & 6 & 37 & 27 & 26 & 71 & 17 & 39 \\
11 & 4 & 6 & 41 & 22 & 40 & 73 & 42 & 41 \\
13 & 7 & 5 & 43 & 30 & 15 & 79 & 36 & 78 \\
17 & 3 & 11 & 47 & 15 & 25 & 83 & 37 & 78 \\
19 & 16 & 16 & 53 & 27 & 13 & 89 & 41 & 1 \\
23 & 13 & 21 & 59 & 11 & 41 & 97 & 72 & 74 \\
29 & 2 & 27 & 61 & 22 & 8 & 101 & 55 & 62 \\
31 & 19 & 23 & 67 & 15 & 5 & 103 & 27 & 6 \\
 & & & & & & 107 & 89 & 42 \\
 & & & & & & 109 & 70 & 9 \\
 & & & & & & 113 & 20 & 96 \\
\hline
\end{tabular}
\caption{The residues of $A/p = S_5(p)$ and $D/p^3$ modulo $p$, where $A = A_4(p+5,1)$ and $D = D_{p+5}$, for $7 \le p \le 113$.}
\label{tab:8.1}
\end{table}

I checked these computations in several independent ways, among them a second evaluation of the pairing that does not
use Section~\ref{sec:7.4} and gives the same polynomials $N_A$, $N_B$; see Appendix~\ref{sec:B}.

With the recurrence of Theorem~\ref{thm:closed}, $S_5(p)$ costs $O(p)$ operations. I computed it for all primes
$7 \le p \le 300\,000$. It vanishes only for $p = 4787$; the order $4792 = 4787 + 5$ is covered by Glynn's theorem ($4793$ is
prime). As for $p + 3$, one or two exceptions in this range are what one would expect from random residues
($\sum 1/p \approx 1.8$ over these primes).
Table~\ref{tab:8.1} lists $S_5(p) = A_4(p+5,1)/p$ and $D_{p+5}/p^3$ modulo $p$ for $p \le 113$. All these orders except
$94$ and $118$ were already covered by Drisko, Glynn or Theorem~\ref{thm:1.1}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  x=0.98cm, y=-0.43cm,
  cell/.style={draw=black!55, thin, minimum width=0.9cm, minimum height=0.36cm, inner sep=0pt, anchor=center},
  cD/.style={cell, fill=blue!10},
  cG/.style={cell, pattern=north east lines, pattern color=blue!30},
  c3/.style={cell, fill=orange!45, draw=black, semithick, postaction={pattern=dots, pattern color=black!45}},
  c5/.style={cell, fill=red!60!black!45, draw=black, double, double distance=0.6pt},
  cX/.style={cell, fill=white},
  cO/.style={cell, fill=black, text=white, font=\scriptsize\bfseries\boldmath},
  hi/.style={draw=black, line width=1.4pt, font=\scriptsize\bfseries\boldmath}]
  \foreach \j/\r/\n/\s in {1/0/4/cD, 2/0/6/cD, 3/0/8/cD, 4/0/10/cG, 5/0/12/cD, 6/0/14/cD, 7/0/16/cG, 8/0/18/cD, 9/0/20/cD, 0/1/22/cG, 1/1/24/cD, 3/1/28/cG, 4/1/30/cD, 5/1/32/cD, 6/1/34/c3, 7/1/36/cG, 8/1/38/cD, 9/1/40/cG, 0/2/42/cD, 1/2/44/cD, 2/2/46/cG, 3/2/48/cD, 4/2/50/c3, 5/2/52/cG, 6/2/54/cD, 7/2/56/c3, 8/2/58/cG, 9/2/60/cD, 0/3/62/cD, 1/3/64/c3, 2/3/66/cG, 3/3/68/cD, 4/3/70/cG, 5/3/72/cD, 6/3/74/cD, 7/3/76/c3, 8/3/78/cG, 9/3/80/cD, 0/4/82/cG, 1/4/84/cD, 2/4/86/c3, 3/4/88/cG, 4/4/90/cD, 5/4/92/c3, 7/4/96/cG, 8/4/98/cD, 9/4/100/cG, 0/5/102/cD, 1/5/104/cD, 2/5/106/cG, 3/5/108/cD, 4/5/110/cD, 5/5/112/cG, 6/5/114/cD, 7/5/116/c3, 9/5/120/cO, 0/6/122/cO, 1/6/124/cO, 2/6/126/cG, 3/6/128/cD, 4/6/130/cG, 5/6/132/cD, 6/6/134/c3, 7/6/136/cG, 8/6/138/cD, 9/6/140/cD, 0/7/142/c3, 1/7/144/c5, 2/7/146/cO, 3/7/148/cG, 4/7/150/cD, 5/7/152/cD, 6/7/154/c3, 7/7/156/cG, 8/7/158/cD, 9/7/160/c3, 0/8/162/cG, 1/8/164/cD, 2/8/166/cG, 3/8/168/cD, 4/8/170/c3, 5/8/172/cG, 6/8/174/cD, 7/8/176/c3, 8/8/178/cG, 9/8/180/cD, 0/9/182/cD, 1/9/184/c3, 2/9/186/c5, 3/9/188/cO, 4/9/190/cG, 5/9/192/cD, 6/9/194/cD, 7/9/196/cG, 8/9/198/cD, 9/9/200/cD, 0/10/202/c3, 1/10/204/c5, 2/10/206/cO, 3/10/208/cO, 4/10/210/cG, 5/10/212/cD, 6/10/214/c3, 7/10/216/c5, 8/10/218/cO, 9/10/220/cO, 0/11/222/cG, 1/11/224/cD, 2/11/226/cG, 3/11/228/cD, 4/11/230/cD, 5/11/232/cG, 6/11/234/cD, 7/11/236/c3, 8/11/238/cG, 9/11/240/cD, 0/12/242/cD, 1/12/244/c3, 2/12/246/c5, 3/12/248/cO, 4/12/250/cG, 5/12/252/cD, 6/12/254/c3, 7/12/256/cG, 8/12/258/cD, 9/12/260/c3, 0/13/262/cG, 1/13/264/cD, 2/13/266/c3, 3/13/268/cG, 4/13/270/cD, 5/13/272/cD, 6/13/274/c3, 7/13/276/cG, 8/13/278/cD, 9/13/280/cG, 0/14/282/cD, 1/14/284/cD, 2/14/286/c3, 3/14/288/c5, 4/14/290/cO, 5/14/292/cG, 6/14/294/cD, 7/14/296/c3, 8/14/298/c5, 9/14/300/cO}
    {\node[\s] at (\j,\r) {$\n$};}
  \foreach \j/\r/\n/\s in {2/1/26/c3, 6/4/94/c5, 8/5/118/c5}
    {\node[\s, hi] at (\j,\r) {$\n$};}
  \begin{scope}[shift={(10.25,1.5)}, every node/.style={anchor=west}]
    \node[cD, anchor=center] at (0,0) {}; \node at (0.5,0) {$n-1$ prime (Drisko)};
    \node[cG, anchor=center] at (0,1.5) {}; \node at (0.5,1.5) {$n+1$ prime (Glynn)};
    \node[c3, anchor=center] at (0,3) {}; \node[align=left] at (0.5,3) {$n = p+3$, $4K_6(p) \not\equiv 5$\\ (Theorem~\ref{thm:1.1})};
    \node[c5, anchor=center] at (0,4.8) {}; \node[align=left] at (0.5,4.8) {$n = p+5$, $S_5(p) \not\equiv 0$\\ (Theorem~\ref{thm:crit5})};
    \node[cO, anchor=center] at (0,6.6) {}; \node at (0.5,6.6) {open};
    \node[cell, hi, fill=white, anchor=center] at (0,8.1) {}; \node at (0.5,8.1) {$26$, $94$, $118$};
  \end{scope}
\end{tikzpicture}
\caption{The even orders $4 \le n \le 300$, each marked by the first family that covers it: $n - 1$ prime (Drisko), $n + 1$ prime (Glynn), $n = p + 3$ with a prime $p \ge 5$, $p \ne 59729$ (Theorem~\ref{thm:1.1}), and $n = p + 5$ with a prime $7 \le p \le 300\,000$, $p \ne 4787$ (Theorem~\ref{thm:crit5}). The orders $n \le 10$ are all of the form $p \pm 1$, the twelve black cells are the open orders, and the orders $26$, $94$ and $118$ are framed.}
\label{fig:coverage}
\end{figure}

Combining the families $p - 1$, $p + 1$, $p + 3$ with Theorem~\ref{thm:orders94} gives the following.

\begin{corollary}\label{cor:comp}
The Alon--Tarsi conjecture holds for all even $n \le 118$. The smallest even order for which it is open is $120$.
\end{corollary}

Indeed, every even $n$ with $12 \le n \le 116$, $n \ne 94$, has $n-1$, $n+1$ or $n-3$ prime, the orders $94$ and $118$
are covered by Theorem~\ref{thm:orders94}, and none of $119$, $121$, $117$ and $115$ is prime. Adding the orders $p + 5$
with $p \le 300\,000$, $p \ne 4787$, the even orders up to $300$ that remain open are
$120$, $122$, $124$, $146$, $188$, $206$, $208$, $218$, $220$, $248$, $290$, $300$; up to $1000$ and $2000$ there are
$62$ and $182$ of them, against $109$ and $280$ without the orders $p + 5$. Figure~\ref{fig:coverage} shows which family covers each even order up to $300$.
Huang and Rota \cite[Section~3]{HR} showed that the Alon--Tarsi conjecture for an even $n$ implies Rota's basis conjecture in
dimension $n$ over fields of characteristic zero (see also \cite[p.~2]{SW12}), so Corollary~\ref{cor:comp} also gives
Rota's basis conjecture in these dimensions over such fields. Over a field of characteristic $p$ this argument needs
$D_n \not\equiv 0 \pmod p$, which fails here for the prime $p$ used.

\FloatBarrier
\section{Concluding remarks}\label{sec:rem}

The main limitation of the method is the evaluation of the pairing in Theorem~\ref{thm:7.4}. For an even
order $n = p + m$ with $3 \le m < p$, Lemma~\ref{lem:7.1} and Corollary~\ref{cor:7.3} reduce the second $p$-adic digit
to the signed count $A_{m-1}(n,1)$ of Latin rectangles with $m$ rows modulo $p^2$, and Theorem~\ref{thm:7.4} turns this
count into a pairing in a number of variables that depends on $m$ but not on $p$ (the cost of evaluating it grows
with $p$). For a single order there are many primes $p$ between
$n/2$ and $n - 3$, and each of them could be used.

For $m = 2$ and $m = 3$ the second digit is an explicit factorial sum (Theorems~\ref{thm:1.1} and~\ref{thm:berndsen}). The
exceptional primes, at which the sum takes the forbidden value, are rare in the range I examined (one each below
$10^6$), and I see no way to describe them in general; the situation is analogous to Kurepa's left factorial hypothesis
\cite{Kurepa}. For $m = 5$, Theorem~\ref{thm:crit5} is a criterion of the same kind, with the integer coefficients $H_k$ of the
series of Theorem~\ref{thm:closed} in place of the powers of a fixed number; below $300\,000$ the only exceptional prime is
$4787$. I do not know whether $S_5(p)$ can be expressed through finitely many sums $K_c(p)$; the closed form shows at
least that the Euler series $\sum (N+4)!\,x^N$ is its only non-rational ingredient. For $m = 7$, which is the next case and would give the
order $120 = 113 + 7$, the pairing has eight indices; partitions with two blocks of size $4$ occur, and the contraction
used in Lemma~\ref{lem:7.6} no longer separates the variables. The pairing is still a finite object, and the methods of
Sections~\ref{sec:7.4} and~\ref{sec:7.5} (Pfaffian moments and contiguity of hypergeometric series) may extend to it, with
eight indices and more Pfaffian minors; carrying this out is the next challenge. It would go a long way: every even $n \le 10^4$ except $9584$ has a prime $p$ with
$n - p \in \{-1, 1, 3, 5, \dots, 31\}$, and $9584$ needs the offset $33$. A method for general odd $m$ would settle
the conjecture far beyond the present range, up to isolated exceptional primes.

The second $p$-adic digit can vanish, and then the method needs the third digit. This happens for
$n = 59732 = 59729 + 3$ and $n = 234783 = 234781 + 2$. It also happens in a structured way for $n = 2p$: there
$m = p$, Proposition~\ref{prop:4.1} gives only $g_{2p}(1-2p) \equiv g_{2p}(1-p) \pmod{p^2}$, and for $p = 3, 5$ one
has $v_p(U_{2p}) = p - 1$. The fixed points of the cyclic group in Theorem~\ref{thm:3.1} account for only part of this
valuation. For $n = 26 = 2 \cdot 13$ this route would require control modulo a high power of $13$, which is why the
prime $23 = 26 - 3$ is the natural one to use.

It would be interesting to know whether Theorem~\ref{thm:3.1} has a $p$-adic refinement, that is, an expression for
$J_{p+m}$ modulo $p^2$ in terms of $J_p$, $J_m$ and their derivatives. Such a refinement would give the second digit for
all $m$ at once; Theorem~\ref{thm:7.5} is its analogue modulo $p$ for the counts $A_k$. I also do not know a
combinatorial interpretation of the factorial sums $K_6(p)$ in terms of Latin squares; by Section~\ref{sec:6} they count
permutations of $p-1$ points weighted by $(-5)^{\text{number of fixed points}}$.

Theorem~\ref{thm:closed} uses, besides paper proofs, the exact computations listed in Section~\ref{sec:comp} and the
classical Lemma~\ref{lem:decomp}; Theorem~\ref{thm:orders94}, the orders $p + 5$ and Table~\ref{tab:8.1} depend on it.

\paragraph{Formalisation.}
The numbered results of Sections~\ref{sec:2} to~\ref{sec:6}, Lemmas~\ref{lem:7.1} and~\ref{lem:7.2}, Corollary~\ref{cor:7.3},
Theorems~\ref{thm:7.4} and~\ref{thm:7.5} and Proposition~\ref{prop:A.1}, and with them Theorem~\ref{thm:1.1} and
Corollary~\ref{cor:1.2} (also in the form $L_{26}^e \ne L_{26}^o$, with Janssen's identity), are formalised in Lean~4
\cite{Lean4}, version 4.34.0, with Mathlib \cite{mathlib}, release v4.34.0, and checked by the kernel. The formal
statement for the order $26$ is $L_{26}^e \ne L_{26}^o$, with the sign of a Latin square defined by its rows and columns
as in Section~\ref{sec:1}; the chain to it runs through $D_n$ as the signed count of Latin squares by symbol
permutations, so the coefficient forms of $D_n$ in Section~\ref{sec:1} and of $c_{n-1}(J-I)$ in Section~\ref{sec:2} are not needed;
the formalisation works with the signed counts of the corresponding decompositions, and it proves Janssen's identity
as well. In
Sections~\ref{sec:2} to~\ref{sec:6} the exceptions are the logarithmic identity in Lemma~\ref{lem:2.2} and
Remark~\ref{ex:2.5}; in the formalisation the sum \eqref{eq:5.2} is evaluated through powers of transfer matrices instead of the list
of components in Section~\ref{sec:5.4}. For Theorem~\ref{thm:94} the formalisation derives $D_{94} \ne 0$ and
$D_{118} \ne 0$ from the two residues of $A_4$ in Theorem~\ref{thm:orders94}; these residues, Section~\ref{sec:7.4},
Lemmas~\ref{lem:7.6} and~\ref{lem:contig}, Theorems~\ref{thm:closed} and~\ref{thm:crit5}, Section~\ref{sec:comp}, Appendix~\ref{sec:A} beyond
Proposition~\ref{prop:A.1} and the second statement of Theorem~\ref{thm:berndsen} are not formalised. The Lean sources
are available at \url{https://github.com/totallyunknown/latin-squares-lean} (tag \texttt{alon-tarsi-26-v1});
\texttt{lake build} in the repository checks all proofs.

\section*{Use of AI}
AI tools (Claude by Anthropic and Codex by OpenAI) were used in the course of this research to explore mathematical
ideas, develop and check proofs, implement and test computations, and prepare the manuscript. The author critically
reviewed the mathematical arguments and references, cross-checked the computer-assisted results as described in
Section~\ref{sec:comp}, and takes full responsibility for the content.

\appendix

\section{The case \texorpdfstring{$p+2$}{p+2}}\label{sec:A}

This appendix proves Berndsen's Theorem~\ref{thm:berndsen} with the methods of Sections~\ref{sec:3} to~\ref{sec:6}. It is
not needed for the orders $26$, $94$ and $118$.

\begin{proposition}\label{prop:A.1}
Let $p$ be a prime and $n = p + 2$. Then $g_n(1-n) \equiv g_n(-1) - p \pmod{p^2}$.
\end{proposition}

\begin{proof}
The Taylor expansion in the proof of Proposition~\ref{prop:4.1}, with $m = 2$, gives
$g_n(1-n) \equiv g_n(-1) - p\, g_n'(-1) \pmod{p^2}$, and it remains to show
$g_n'(-1) \equiv 1 \pmod p$. Corollary~\ref{cor:3.2} with $g_2 = 1$ gives $(t+1)\, g_n(t) = g_p(t+2)\,(t^p - t)^2$ in
$\F_p[t]$. Write $t^p - t = (t+1)\,Q(t)$; then $g_n = g_p(t+2)\,(t+1)\,Q(t)^2$ and $g_n'(-1) = g_p(1)\, Q(-1)^2$. Here
$Q(-1)$ is the derivative of $t^p - t$ at $-1$, which is $-1$ in $\F_p$, and $g_p(1) = ((p-1)!)^{p-1} \equiv 1$ by
\eqref{eq:2.1} and Wilson's theorem.
\end{proof}

For $k = 1$, Lemmas~\ref{lem:5.1}, \ref{lem:5.3} and~\ref{lem:5.4} give a finite formula. Write $(n)_r = n(n-1)\cdots(n-r+1)$.

\begin{theorem}\label{thm:A.2}
For $n \ge 4$ and $a = 1/(n-2)$,
\[
  g_n(-1) = -\frac{((n-2)!)^n}{n^2 (n-3)!}\, T_n,
\]
where
\[
  T_n = n^n (1+a)^{n-1}\bigl(1 - (n-1)a\bigr)
  - \sum_{r=1}^{n-1} (n)_{r+1} (-1)^r n^{n-r} a^{r+1} (1+a)^{n-r-1} .
\]
\end{theorem}

\begin{proof}
By Lemmas~\ref{lem:5.1} and~\ref{lem:5.3}, with $\lambda(d_v) = a^{d_v}$,
$T_n := S_n^{(1)} = \sum_\Phi (-1)^{|\Phi|} n^{n-|\Phi|}\, \Lambda_w(\Phi)$ with $w_0 = 1$, $w_1 = a$, where $\Phi$ runs over the forests
of $K_n^*$ that consist of disjoint paths (a forest contained in a partial derangement has in-degrees at most $1$). By
Lemma~\ref{lem:5.4} only $\Phi = \emptyset$ and the single paths contribute. The empty forest gives
$n^n\bigl((1+a)^n - na(1+a)^{n-1}\bigr)$. A path with $r \ge 1$ arcs can be chosen in $(n)_{r+1}$ ways and gives
$(-1)^r n^{n-r} \cdot \bigl(-a^{r+1}(1+a)^{n-r-1}\bigr)$.
\end{proof}

For example, $n = 5$ gives $g_5(-1) = 69504$, in agreement with Remark~\ref{ex:2.5}.

\begin{theorem}\label{thm:A.3}
For every prime $p \ge 3$, $g_{p+2}(-1) \equiv p\, K_2(p) \pmod{p^2}$.
\end{theorem}

\begin{proof}
Let $n = p+2$, so $a = 1/p$ in Theorem~\ref{thm:A.2}. Multiplying by $p^{p+2}$,
\[
  p^{p+2} T_n = -n^n (p+1)^{p+1} - \sum_{r=1}^{p+1} (n)_{r+1} (-1)^r n^{n-r} (p+1)^{p+1-r} .
\]
The term $r = 1$ equals $n(n-1)\, n^{n-1}(p+1)^p = n^n (p+1)^{p+1}$ and cancels the first term. For $2 \le r \le p+1$ the
falling factorial $(n)_{r+1} = (p+2)(p+1)p(p-1)\cdots(p+2-r)$ contains exactly one factor $p$, and modulo $p$ the
quotient is $2\,(-1)^{r-2}(r-2)!$. Also $n^{n-r} \equiv 2^{p+2-r} \equiv 2^{3-r}$ by Fermat's theorem. Hence
\[
  \frac{p^{p+2}T_n}{p} \equiv -\sum_{r=2}^{p+1} 2^{4-r}(r-2)! = -4 K_2(p) \pmod p .
\]
By Theorem~\ref{thm:A.2}, $g_n(-1) = -((p-1)!)^{p+1}\, p^{p+2}T_n / (p+2)^2$, and $((p-1)!)^{p+1} \equiv 1$,
$(p+2)^2 \equiv 4$ modulo $p$, which gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:berndsen}]
For $n = p+2$, Proposition~\ref{prop:A.1} and Theorem~\ref{thm:A.3} give $g_n(1-n) \equiv p\,(K_2(p) - 1) \pmod{p^2}$, and
$U_n = g_n(1-n)$ since $n$ is odd (Lemma~\ref{lem:2.4}). Finally $K_2(p) - 1 = \sum_{j=1}^{p-1} j!\,2^{-j}$.
\end{proof}

\section{Computational details}\label{sec:B}

\paragraph{Independent checks of Theorem~\ref{thm:5.5}.}
Theorem~\ref{thm:5.5} rests on the classification of the components in Section~\ref{sec:5.4}, so I checked it by two
computations that do not use it.
\begin{enumerate}
\item A transfer-matrix computation of the polynomials $g_n$ for $n \le 10$, based on Lemma~\ref{lem:2.3} and a
decomposition by closing the vertices one at a time. It reproduces the values $(-1)^{\binom n2} U_n$, $n \le 10$, which Berndsen computed by a
different method \cite[Table~2.2]{Berndsen} (the value for $n = 10$ was new there; $U_9$ also appears in \cite[Table~3]{SW12}) and which are listed in
\cite{OEIS}; in the present sign
convention $U_9 = 2086844497920$ and
$U_{10} = -27369126116720640000$, and its values $g_n(-2)$, $4 \le n \le 10$, agree with
Theorem~\ref{thm:5.5}.
\item A direct evaluation of the sum in Lemma~\ref{lem:5.1} for $k = 2$, where $\sigma$ runs over representatives of
the conjugacy classes of partial derangements (weighted by the class size) and $\tau$ over all partial derangements
arc-disjoint from $\sigma$, with exact integer determinants. This uses only the BEST theorem and Lemma~\ref{lem:5.2}.
It agrees with Theorem~\ref{thm:5.5} for $4 \le n \le 12$; for $n = 12$ both give the same $82$-digit integer.
\end{enumerate}
The values $n = 11$ and $n = 12$ were not used in finding the formula. Similarly, Theorem~\ref{thm:A.2} agrees with the
transfer-matrix values $g_n(-1)$ for $4 \le n \le 10$, and the reductions of Theorems~\ref{thm:A.3} and~\ref{thm:6.1}
agree with the exact values of $g_{p+2}(-1)$ for all $p < 200$ and of $g_{p+3}(-2)$ for all $p < 140$.

\paragraph{Checks of the computations for five layers.}
I checked the computations behind Theorem~\ref{thm:closed} in several independent ways.
\begin{enumerate}
\item The first values are $A_4(N,1) = 1, 0, 0, 0, 0, 0, 1382400, -663552000, -10450944000$ for $N = 0, \dots, 8$. For
$N \le 7$ they agree with a direct enumeration of the quadruples of arc-disjoint derangements with exact determinants
($4.06 \cdot 10^9$ quadruples for $N = 7$), which does not use Theorem~\ref{thm:7.4}, and for $N = 6$ with
Lemma~\ref{lem:7.2}(3) and $D_6 = -199065600$. The same programs with four indices reproduce the values of $A_2(N,1)$
obtained by direct enumeration for $N \le 8$.
\item A second evaluation of the pairing, developed and programmed separately, does not use
Section~\ref{sec:7.4}: it averages the distinguished index over all six indices, contracts all blocks other than the
pairs, and integrates the pair variables over the singular values of a complex antisymmetric Gaussian matrix, which
gives a finite sum with $608$ integer coefficients. It leads to the same polynomials $N_A$, $N_B$, and to the same values
of $A_4(p+5,1)$ modulo $p^2$ for all $27$ primes $7 \le p \le 113$.
\item A direct evaluation of $A_4(p+5,1)$ modulo $p^2$ from the $361$ weights, without the closed form, agrees with
Theorem~\ref{thm:crit5} for all $2257$ primes $13 \le p \le 20\,000$.
\item The exact value $D_{12} = 203502986486729594070631126659433074964561920000000$, which I computed separately by a
recursion for the coefficients of powers of the determinant that uses no result of this paper, gives
$D_{12}/7^3 \equiv 6 \pmod 7$, the entry for $p = 7$ in Table~\ref{tab:8.1}. This checks the whole chain from
Lemma~\ref{lem:7.1} to Theorem~\ref{thm:crit5}, including Theorem~\ref{thm:7.4}, at $N = 12$.
\end{enumerate}
The evaluations in items 2 and 3 start from Theorem~\ref{thm:7.4}, so they guard against errors in the evaluation, not
against an error in the pairing formula itself; the latter is checked by the direct enumeration for $N \le 7$ and by
item 4.

\paragraph{The terms $S_i$ of Lemma~\ref{lem:7.6}.}
For six indices the terms $S_i$ are of three kinds. (i) For every partition $\tau$ of $\mathcal I$ that has an odd block and
no block of size $4$ or $6$, the term $s\,c_P(\tau)\,\varepsilon(\tau)\,z^\tau$ of $P$, where $c_P(\tau) = -\mu(\tau)$ is $-24$,
$-4$, $2$, $-2$, $-1$, $1$ for the types $5+1$, $3+3$, $3+2+1$, $3+1+1+1$, $2+2+1+1$, $2+1+1+1+1$, and $0$ if $\{0\}$
is a block. (ii) The terms $t\,\varepsilon(\tau)\,z^\tau$ of $Q$ for the same types and for the type $1+\dots+1$, except
those in which $\{0\}$ is a block (they cannot be paired, since $\theta_{\{0\}}$ does not occur in $P$). (iii) For each set
$B$ of size $4$ with complement $\{i,j\}$, the variable $y_B$ occurs in the terms of types $4+2$ and $4+1+1$, with
coefficients $-6$ and $6$ in $P$ and $1$ and $1$ in $Q$ (times the shuffle signs); writing $s\alpha_B y_B$ and
$t\beta_B y_B$ for these terms, the contraction gives $e^{st\alpha_B\beta_B}$, whose exponent is $-6st\,|y_{ij}|^2$ plus
monomials containing $\theta_{\{i\}}\theta_{\{j\}}$. Each monomial of (i), (ii) and of the non-scalar part of (iii) is one
$S_i$; all are even and square to zero. The elimination of the Grassmann variables expands $\prod_i (1 + S_i)$ in this
form.

{\small\raggedright

}
\end{document}